\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable,geometry,hyperref,mathrsfs}
\hypersetup{hidelinks,pdftitle={Differential Spectra over Fields of Order 3 Modulo Four}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\newcommand{\DS}{\operatorname{DS}}
\newcommand{\Tr}{a_q}

\newcommand{\C}{\mathcal C}
\newcommand{\E}{\mathcal E}

\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks[2]
\title{Differential Spectra of Quadratic-Character Binomials for \(q\equiv3\pmod4\)}
\author{}
\date{}

\begin{document}\maketitle\begin{abstract}
Let $q=p^n\equiv3\pmod4$ and let $\eta$ be the quadratic character of $\F_q$. We determine the differential spectrum of $F_u(x)=x^2(u+\eta(x))$ through finite-field character sums. For $u\notin\{0,\pm1,\pm3\}$, the spectrum has two uniform asymptotic forms according to $\eta(u^2-1)$. Explicit sign projections yield highest-frequency bounds, with reduced weighted genus budgets $97$ in the four-solution layer and $321$ and $313$ in the five-solution layer. An exact joint Kummer representation of the four genus-five terms is also obtained; its conductor includes the points at infinity, so it does not improve these budgets. Elementary product identities and a two-adic refinement give uniform sufficient analytic cutoffs $37315$, $412427$, and $392139$ in the respective layers. Together with exhaustive finite computations, these bounds give sharp largest exceptional field sizes $827$ and $4219$; all $8780$ recorded exceptional pairs have been independently recomputed. A new full five-layer replay up to $10000$ confirms all $8336$ recorded five-layer exceptions; completeness beyond this range relies on the historical exhaustive searches. Special parameters admit separate character-sum formulas, and a multiplicity-polynomial formula provides a second exact representation. Our approach refines the eventual uniformities of Mesnager and Wu and distinguishes the theoretical cutoffs from the computationally assisted sharp classification.
\end{abstract}



\section{Introduction}\label{sec:intro}
Differential cryptanalysis, introduced by Biham and Shamir \cite{BS}, studies the propagation of input differences through nonlinear components of a cipher. Over a finite field $\F_q$, the relevant arithmetic object is the distribution of the values of the derivative $D_aF(x)=F(x+a)-F(x)$. For a mapping $F:\F_q\to\F_q$, put
\begin{equation}\label{eq:definitions}
 \Delta_F(a,b)=\#\{x\in\F_q:D_aF(x)=b\},\qquad
 \delta_F=\max_{a\in\F_q^*,\ b\in\F_q}\Delta_F(a,b).
\end{equation}
Nyberg's differential uniformity \cite{Nyberg} measures the largest entry in the difference distribution table. A function with $\delta_F=1$ is perfect nonlinear (PN), and one with $\delta_F=2$ is almost perfect nonlinear (APN). Although the uniformity controls the largest differential probability, it does not describe the distribution of the remaining entries. This motivates the study of the differential spectrum $\DS(F)=(\omega_i)_{i\ge0}$, where
\begin{equation}\label{eq:spectrum}
 \omega_i=\#\{(a,b)\in\F_q^*\times\F_q:\Delta_F(a,b)=i\}.
\end{equation}
The spectrum gives finer information about differential behavior and is also useful in the study of ambiguity and related invariants of finite-field mappings. Its entries satisfy $\sum_i\omega_i=\sum_i i\omega_i=q(q-1)$.

The construction of functions with low differential uniformity in odd characteristic is of particular interest in algebraic cryptography. In addition to the classical requirements on nonlinear components, arithmetization-oriented constructions seek efficient arithmetic descriptions. The binomial family considered in \cite{BP} is
\begin{equation}\label{eq:family}
 F_u(x)=x^{(q+3)/2}+ux^2=x^2(u+\eta(x)),\qquad u\in\F_q.
\end{equation}
Throughout this article $q\equiv 3\pmod4$. For comparison with Mesnager and Wu \cite{MW}, put $G_v(x)=x^2(1+v\eta(x))$. For $u\ne0$ we have the exact identity
\begin{equation}\label{eq:conversion}
 F_u=uG_{1/u},\qquad \Delta_{F_u}(c,t)=\Delta_{G_{1/u}}(c,t/u).
\end{equation}
Consequently uniformities and spectra agree, and $u=\pm3$ corresponds to $v=\pm1/3$ (when $p>3$). In particular $\eta(u^2-1)=\eta(-1)\eta(v^2-1)$. We retain the patched-monomial parameter $u$, used in Question~8.1 of Bartoli and St\u anic\u a \cite{BS2026}; no change of exceptional sets under reciprocation is implicit. The case $u=0$ is a separate monomial, whereas $G_0=x^2$ is PN. The problem here is differential rather than boomerang uniformity. Our principal objective is to answer Question~8.1 of \cite{BS2026} in the residue class $q\equiv3\pmod4$: determining every differential frequency, not merely the largest one. In particular, we seek explicit positivity estimates for the maximal frequencies and an exact description of the exceptional parameters.

Budaghyan and Pal \cite{BP} gave the upper bound five for the nonspecial binomials in this residue class. Mesnager and Wu \cite[Corollary~1 and Theorems~3--6]{MW} proved the eventual generic uniformities four and five and treated $v=\pm1/3$. Their generic sufficient field-size bound in Theorems~3 and~4 is $27535^2$. Their Theorem~7 determines the spectrum at $v=\pm1$; this is not claimed here as a new result. A complementary result of Bartoli and St\u anic\u a \cite{BS2026} proves that this patched-monomial family is not APN for $q\ge2719$ and $u\notin\{0,\pm1\}$. That result rules out eventual APN behavior, whereas the present paper determines the exact generic differential uniformity (four or five) and the finite exceptional parameters; we do not claim the APN non-existence result as new. The contribution of this article is threefold. First, we give exact formulas for the entire generic spectrum (Theorem~\ref{thm:exact}) and prove the two main-term vectors. Second, we derive short positivity certificates for the highest frequencies, reducing the required field sizes through explicit character identities and arithmetic refinements (Sections~\ref{sec:bounds} and \ref{sec:integer}). Third, the analytic bounds are combined with exhaustive finite searches to determine the sharp largest exceptional fields (Theorem~\ref{thm:classification}). Table~\ref{tab:headline} summarizes the generic classification.
\begin{table}[htbp]\centering
\begin{tabular}{lrr}\toprule
Condition & Uniformity above the last exception & Last exceptional $q$\\\midrule
$\eta(u^2-1)=1$ &4&827\\
$\eta(u^2-1)=-1$&5&4219\\\bottomrule
\end{tabular}
\caption{Sharp generic thresholds, obtained by analytic bounds and exhaustive computation.}\label{tab:headline}
\end{table}
The proof uses elementary finite-field calculations wherever possible. The Weil--Serre bound is the general estimate for the character sums; all the cross-order cancellations follow from finite-field character identities, including a quadratic-fiber replacement for the genus-two Richelot identity. Further fiber transformations improve the arithmetic bounds by exhibiting alternative split models. The remaining special parameters and an independent polynomial multiplicity formula are treated in the final mathematical sections. The resulting analytic cutoffs and the finite classification are logically distinct: the former hold without a search, whereas the latter uses complete finite coverage. A new replay through $q=10000$ checks the entire range containing the recorded five-layer exceptions. The remaining historical intervals and their independent coverage audit are described in Section~\ref{sec:census}.

The paper is organized as follows. Section~\ref{sec:branches} normalizes the differential equation and establishes the branch counts and upper bounds. Section~\ref{sec:projection} constructs the character projections, proves geometric independence and gives the exact and asymptotic spectra. Section~\ref{sec:bounds} derives the highest-frequency estimates by signed quotient and cross-order identities, including the joint Kummer comparison. Section~\ref{sec:integer} refines the analytic cutoffs through trace congruences and integer endpoints. Section~\ref{sec:census} gives the finite classification, sharpness witnesses and reproducibility protocol. Section~\ref{sec:polynomial} gives an independent multiplicity formula using Hasse derivatives, and Section~\ref{sec:special} treats the special parameters. The final section summarizes the conclusions and remaining analytic questions.

\section{Normalized differential equations}\label{sec:branches}
Throughout, $q=p^n\equiv3\pmod4$, and $\eta$ is extended by zero. In particular $e=\eta(-1)=-1$. Put $h=\eta(2)$ and $m_q=\lfloor2\sqrt q\rfloor$. For a logical condition $P$, write $\ind{P}$ for its indicator. Set
\[
 d_u(t)=\Delta_{F_u}(1,t),\qquad N_i(u)=\#\{t\in\F_q:d_u(t)=i\}.
\]
\begin{lemma}\label{lem:norm}
For every $u\in\F_q$ and $i\ge0$,
\begin{equation}\label{eq:norm}
 \omega_i(q,u)=\frac{q-1}{2}(N_i(u)+N_i(-u)).
\end{equation}
In particular the spectra for $u$ and $-u$ agree. Moreover $d_u(t)=d_{-u}(t)$, so $\omega_i=(q-1)N_i(u)$.
\end{lemma}
\begin{proof}
For $a\ne0$, write $x=ay$ and $s=\eta(a)$. Then $F_u(ay)=a^2s F_{su}(y)$, so the normalized output difference is $b/(a^2s)$. Each square class of $a$ has $(q-1)/2$ elements. Since $e=-1$, the identity $F_u(-y)=-F_{-u}(y)$ gives $d_u(t)=d_{-u}(t)$ by replacing $y$ with $-y-1$.
\end{proof}
For the moment assume $u\ne\pm1$. To distinguish parameter constants from input and output differences, put
\begin{equation}\label{eq:ab}
 a=u+1,\quad b=u-1,\quad D=ab,\quad A=\eta(a),\quad B=\eta(b).
\end{equation}
The use of $a,b$ in the rest of the proof always refers to these constants. For $x\notin\{0,-1\}$, separate the four ordered pairs $(\eta(x),\eta(x+1))$. The resulting equations and candidates are listed in Table~\ref{tab:branch}. The candidate roots in a quadratic branch are counted only once if its discriminant is zero, and are absent if it is a nonsquare.
\begin{table}[htbp]\centering\small
\begin{tabular}{c l l}\toprule
Sign pair & Equation & Candidates \\ \midrule
$(+,+)$ & $a(2x+1)=t$ & $L_+=(t-a)/(2a)$\\
$(-,-)$ & $b(2x+1)=t$ & $L_-=(t-b)/(2b)$\\
$(-,+)$ & $2x^2+2ax+a=t$ & $R_\pm=(-a\pm z)/2$, $z^2=D+2t$\\
$(+,-)$ & $-2x^2+2bx+b=t$ & $S_\pm=(b\pm w)/2$, $w^2=D-2t$\\\bottomrule
\end{tabular}
\caption{The four branches of the normalized differential equation.}\label{tab:branch}
\end{table}
The two excluded inputs contribute $\ind{t=a}+\ind{t=-u-e}$. Define $n_R(t)$ and $n_S(t)$ by counting the distinct candidates of the corresponding mixed branch that satisfy its signs. The exact row count, valid also at the boundary, is
\begin{equation}\label{eq:direct}
\begin{split}
 d_u(t)={}&\ind{t=a}+\ind{t=-u-e}
 +\ind{\eta(L_+)=\eta(L_++1)=1}\\
 &+\ind{\eta(L_-)=\eta(L_-+1)=-1}+n_R(t)+n_S(t).
\end{split}
\end{equation}
This formula involves at most six candidate roots and two endpoint indicators; the endpoints replace candidates with zero characters, rather than adding to six distinct generic roots. The product identities
\begin{equation}\label{eq:products}
\begin{aligned}
 R_+R_-&=-aL_+=(a-t)/2, & (R_++1)(R_-+1)&=-b(L_-+1)=-(b+t)/2,\\
 S_+S_-&=bL_-=(t-b)/2, &(S_++1)(S_-+1)&=a(L_++1)=(t+a)/2
\end{aligned}
\end{equation}
link the four branches. They are the basis of the simultaneous sign construction below.

\subsection{A priori upper bounds}
Call $u$ generic if $u\notin\{0,\pm1,\pm3\}$, and set $D=ab$ as in \eqref{eq:ab}. In this domain both $s_0=a(u-3)$ and $r_0=b(u+3)$ are nonzero. Together with $ab\ne0$ and $u\ne0$, this excludes collisions and ramification in the four endpoint fibers used in Lemma~\ref{lem:div}.
\begin{lemma}\label{lem:max}
For generic $u$,
\begin{equation}\label{eq:max}
\delta_{F_u}\le \begin{cases}4,&AB=1,\\5,&AB=-1.\end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Away from $t=\pm a,\pm b$, let $H_1,H_2,H_3,H_4$ be the characters of $L_+,L_++1,L_-,L_-+1$, respectively. If both $R$ roots satisfy their prescribed signs, the product identities \eqref{eq:products} give $H_1=-A,H_4=-B$. If both $S$ roots do so, they give $H_3=B,H_2=A$. Therefore when both mixed branches contribute two roots, neither linear branch is valid. Five solutions must instead use both linear candidates, one mixed pair and one root from the other mixed branch. If the double pair is $R$, validity of the two linears forces $A=-1,B=1$; if it is $S$, it forces $A=1,B=-1$. This proves the bounds away from endpoints, including repeated discriminant roots, which contribute at most one distinct solution.

At $t=a$ the endpoint $x=0$ contributes one solution. The other $R$ root can be valid only if $A=1$; the $L_-$ candidate can be valid only if $B=-1$. Thus at most five roots occur, and at most four if $A=B$. The value $t=-b$ follows by the transformation $u\mapsto-u$, $x\mapsto-x-1$ in Lemma~\ref{lem:norm} (with the corresponding change in the endpoint). At $t=b$ and $t=-a$ the spurious zero-character candidate is not an endpoint solution, one linear branch is absent and the mixed branch containing that candidate contributes at most one. This gives at most four solutions there.
\end{proof}

\paragraph{Notation and sign conventions.}
Table~\ref{tab:notation} separates fixed field and parameter data from signs that vary with a point on a conic. The order of the eight root functions will be used throughout the highest-frequency calculations.
\begin{table}[htbp]\centering\small
\begin{tabular}{p{.32\linewidth}p{.60\linewidth}}\toprule
Notation & Meaning \\\midrule
$q=p^n$, $\eta$, $e=-1$, $h=\eta(2)$ & Field and quadratic-character constants \\
$a,b,D$; $A,B$ & $u+1,u-1,ab$; $\eta(a),\eta(b)$ \\
$r_0,s_0$; $c,d,v$ & $b(u+3),a(u-3)$; $\eta(s_0),\eta(r_0),\eta(u)$ \\
$m_q$; $d_u(t),N_i(u)$ & $\lfloor2\sqrt q\rfloor$; normalized difference count and row frequencies \\
$t,z,w$; $H_1,\ldots,H_4$ & Output, discriminant roots, and characters of $L_+,L_++1,L_-,L_-+1$ \\
$f_1,\ldots,f_8$ & $R_+,R_-,R_++1,R_-+1,S_+,S_-,S_++1,S_-+1$ on the double-square conic \\
$\boldsymbol\sigma,\boldsymbol\tau$; $\boldsymbol s_1,\boldsymbol s_2$ & Local sign vectors, actual characters, and prescribed four-solution patterns \\
$T_J$, $\Tr(H)$ & Complete Frobenius traces of product covers and polynomial models \\\bottomrule
\end{tabular}
\caption{Global parameter data (first three rows) and local counting and trace notation. The eight-function indexing applies to the double-square conic only.}\label{tab:notation}
\end{table}
\section{Exact character-sum formulas and asymptotic spectra}\label{sec:projection}
\subsection{The four twisted conics}
Fix a nonsquare $\xi\in\F_q^*$. For $\alpha,\beta\in\{1,\xi\}$, define the smooth projective conic with affine chart
\begin{equation}\label{eq:conic}
 \C_{\alpha,\beta}:\ \alpha z^2+\beta w^2=2D,
 \qquad t=(\alpha z^2-D)/2.
\end{equation}
We use the punctured conic $\C_{\alpha,\beta}^{\circ}$ obtained by removing infinity and all fibers over
\begin{equation}\label{eq:boundary}
 \E_u=\{a,-a,b,-b,D/2,-D/2\}.
\end{equation}
For $t\notin\E_u$, there is exactly one choice of $(\alpha,\beta)$ for which the fiber has rational points, and it contains four points. Define an ordered list $\boldsymbol f$ of nonzero rational functions on the punctured conic by concatenating the following two blocks:
\begin{equation}\label{eq:blocks}
\begin{array}{c|l|c|l}
\alpha&\text{first block}&\beta&\text{second block}\\ \hline
1&(R_+,R_-,R_++1,R_-+1)&1&(S_+,S_-,S_++1,S_-+1)\\
\xi&(L_+,L_-+1)&\xi&(L_-,L_++1).
\end{array}
\end{equation}
The length $r$ of the list is $4$, $6$, or $8$. On a square block the variables $z,w$ in Table~\ref{tab:branch} are actual discriminant roots; in a nonsquare block the corresponding quadratic branch is absent.

For $\boldsymbol\sigma\in\{\pm1\}^r$ we now give a completely explicit sign rule. If the first block has length four, denote its signs by $(r_1,r_2,r_3,r_4)$ and put
\[
 H_1=eAr_1r_2,\quad H_4=eBr_3r_4,\quad
 R_\eps=\ind{r_1=-\eps,r_3=\eps}+\ind{r_2=-\eps,r_4=\eps}.
\]
If it has length two, let $(H_1,H_4)$ be its signs and set $R_\eps=0$. If the second block has length four, denote its signs by $(s_1,s_2,s_3,s_4)$ and put
\[
 H_3=Bs_1s_2,\quad H_2=As_3s_4,\quad
 S_\eps=\ind{s_1=\eps,s_3=-\eps}+\ind{s_2=\eps,s_4=-\eps}.
\]
Otherwise let $(H_3,H_2)$ be its signs and set $S_\eps=0$. For $\eps=\pm1$ define
\begin{equation}\label{eq:signrule}
 M_\eps(\boldsymbol\sigma)=\ind{H_1=H_2=\eps}+\ind{H_3=H_4=-\eps}+R_\eps+S_\eps.
\end{equation}
For an actual point, $M_+=d_u(t)$, while $M_-=d_{-u}(-t)$: indeed $-F_{-u}(x)=x^2(u-\eta(x))$, so reversing all character requirements gives the second row.

\subsection{Exact coefficient construction and symmetry reduction}
For $J\subseteq[r]=\{1,\ldots,r\}$ put $f_J=\prod_{j\in J}f_j$ and define
\begin{equation}\label{eq:coeff}
 c_i(\alpha,\beta,J)=\sum_{\boldsymbol\sigma\in\{\pm1\}^r}
 (\ind{M_+(\boldsymbol\sigma)=i}+\ind{M_-(\boldsymbol\sigma)=i})\prod_{j\in J}\sigma_j,
\qquad
 S_J=\sum_{P\in\C_{\alpha,\beta}^{\circ}(\F_q)}\eta(f_J(P)).
\end{equation}
The coefficient rule involves no search over field elements. It is a finite integer formula with at most $256$ sign vectors. Let $B_i(v)=\#\{t\in\E_u:d_v(t)=i\}$ for $v=\pm u$ (the boundary set is invariant under $u\mapsto-u$).
\begin{theorem}\label{thm:exact}
For every $u\ne\pm1$ and $i\ge0$, the differential spectrum entry $\omega_i(q,u)$ is given by
\begin{equation}\label{eq:exact}
 \boxed{\omega_i(q,u)=\frac{q-1}{2048}\left[1024(B_i(u)+B_i(-u))+
 \sum_{\alpha,\beta}\,2^{8-r}\sum_{J\subseteq[r]}c_i(\alpha,\beta,J)S_J\right].}
\end{equation}
All boundary values are given by \eqref{eq:direct}. The formula holds also for $u=0,\pm3$, even when square classes are dependent.
\end{theorem}
\begin{proof}
For a vector of actual nonzero characters $\boldsymbol\tau$ the identity
\[\ind{\boldsymbol\tau=\boldsymbol\sigma}=2^{-r}\prod_{j=1}^r(1+\sigma_j\tau_j)\]
projects onto a prescribed sign vector. Expand the two indicators of \eqref{eq:signrule} by this identity, sum over each punctured conic, and divide by four to account for the fiber size. Finally use Lemma~\ref{lem:norm} and add the omitted values. This gives exactly \eqref{eq:exact}.
\end{proof}
The following transformations preserve the punctured-conic sums, up to a constant character factor:
\[
 (z,w)\mapsto(-z,w),\qquad (z,w)\mapsto(z,-w),\qquad
 (z,w,t)\mapsto(w,z,-t).
\]
The last transformation interchanges the two conic twists and sends each function to the negative of its reversed counterpart. Indeed $R_\pm(-t)=-S_\mp(t)-1$ and $L_\pm(-t)=-L_\pm(t)-1$, with the appropriate interchanged roots. Thus the sign attached to a product of $|J|$ functions is $e^{|J|}$. If a stabilizer has sign $-1$, its sum vanishes. For each orbit choose a representative $O$ and sum the original coefficients $2^{8-r}c_i$ with these signs, writing the result $W_i(O)$. The ordinary orbit counts are
\begin{table}[htbp]\centering
\begin{tabular}{lrrr}\toprule
Discriminant classes & Original & Two root flips & Including exchange\\\midrule
Both nonsquare &16&16&10\\
Exactly one square &128&80&40\\
Both square &256&100&55\\\midrule
Total&400&196&105\\\bottomrule\end{tabular}
\caption{Number of character-product orbits, including the three empty products.}\label{tab:orbits}
\end{table}
For example the root-flip orbit counts for a length-four block are $10$ (two pairs interchanged simultaneously), and for a length-two block are $4$. Swapping the two identical groups gives $10\cdot11/2=55$ in the double-square case and $4\cdot5/2=10$ in the double-nonsquare case. Consequently \eqref{eq:exact} has at most $102$ potential nonempty orbit representatives. In fact the finite coefficient enumeration in \eqref{eq:coeff} leaves $89$ representatives with at least one nonzero frequency coefficient when $AB=1$ and $98$ when $AB=-1$, in the present residue class. The signed coefficient rule, rather than a long list of field-dependent coefficients, determines the representation uniquely once representatives are chosen.

\subsection{Divisors, Frobenius traces and main terms}
Call a parameter \emph{generic} if $u\notin\{0,\pm1,\pm3\}$. We prove the precise geometric independence needed for the estimates.
\begin{lemma}\label{lem:div}
For a generic parameter, on each conic \eqref{eq:conic} the functions in \eqref{eq:blocks} have independent square classes over $\overline{\F}_q(\C_{\alpha,\beta})$. If a nonempty product includes $k$ functions from square blocks and $\ell$ from nonsquare blocks, its double cover has genus
\begin{equation}\label{eq:genus}
 g_J=k+2\ell+(k\bmod2)-1.
\end{equation}
\end{lemma}
\begin{proof}
The four values $a,-b,b,-a$ are pairwise distinct because $u\notin\{0,\pm1\}$. We describe the zero divisors explicitly. In a square $R$-block, the zeros of $R_+,R_-,R_++1,R_-+1$ occur respectively at $z=a,-a,b,-b$. The first two lie over $t=a$, and the last two over $t=-b$. At $z=\pm a$ the residual coordinate satisfies $\beta w^2=2D-a^2=a(u-3)$, while at $z=\pm b$ it satisfies $\beta w^2=2D-b^2=b(u+3)$. These values are nonzero in the generic domain. Hence each zero consists of two distinct geometric points, is simple, and is disjoint from the zeros of the other three functions. The same argument for a square $S$-block gives zeros at $w=-b,b,-a,a$, over $t=b,b,-a,-a$, respectively; the residual coordinates satisfy $\alpha z^2=b(u+3)$ or $\alpha z^2=a(u-3)$ and are nonzero. In a nonsquare block the two functions are linear in $t$: the first block has zero fibers $t=a,-b$, and the second has zero fibers $t=b,-a$. Each such fiber consists of four geometric points. The map to $t$ is unramified at these four endpoint values, since neither coordinate vanishes there; thus these zeros are simple. The four fibers are pairwise disjoint. Consequently every function in the list has a finite zero point at which all the other functions are nonzero. Every nonempty product therefore has an odd valuation at such a private point, proving independence in $\overline{\mathbb F}_q(\mathcal C_{\alpha,\beta})^*/\overline{\mathbb F}_q(\mathcal C_{\alpha,\beta})^{*2}$.\par
At each of the two geometric points at infinity, a square-block function (linear in $z$ or $w$) has a simple pole, whereas a nonsquare-block function (linear in $t$) has a double pole. Thus the product has odd valuation at both points at infinity exactly when $k$ is odd. The total number of geometric branch points is therefore
\[
 B_J=2k+4\ell+2(k\bmod2).
\]
Riemann--Hurwitz for the degree-two cover of the genus-zero conic gives $2g_J-2=-4+B_J$, which is precisely \eqref{eq:genus}. This also identifies the square-free polynomial degree after rational parametrization: its finite branch points are the finite zeros above, and the parity of its degree records the branch point at infinity.
\end{proof}
Each smooth conic over a finite field has $q+1$ rational points and is rational. Choose a rational point $(z_0,w_0)$ and parametrize by $w-w_0=\lambda(z-z_0)$. With $Q=\alpha+\beta\lambda^2$,
\begin{equation}\label{eq:param}
 z=z_0-\frac{2(\alpha z_0+\beta\lambda w_0)}{Q},\qquad
 w=w_0-\frac{2\lambda(\alpha z_0+\beta\lambda w_0)}{Q}.
\end{equation}
Every square-block function is $P_j/Q$ with $\deg P_j\le2$, and every nonsquare-block function is $P_j/Q^2$ with $\deg P_j\le4$. Thus, up to a square in $\F_q(\lambda)$, the product is
\begin{equation}\label{eq:poly}
 H_J(\lambda)=\operatorname{sf}\left(Q^{k\bmod2}\prod_{j\in J}P_j\right),
\end{equation}
where $\operatorname{sf}$ removes even multiplicities while retaining the constant square class. Let $T_J=\Tr(H_J)=q+1-\#\{\text{smooth projective }Y^2=H_J(X)\}(\F_q)$. In general, for a point $P$ on the conic, define $\eta_P(f_J)$ to be zero if its valuation is odd, and otherwise the character of its leading local unit. This is independent of the choice of local parameter. The cover has $1+\eta_P(f_J)$ rational points above $P$, so
\begin{equation}\label{eq:trace}
 S_J=-T_J-\sum_{P\in\C_{\alpha,\beta}(\F_q)\setminus\C_{\alpha,\beta}^{\circ}(\F_q)}\eta_P(f_J)
\end{equation}
for a nonempty generic product. For the empty product replace $-T_J$ by $q+1$. A square-free polynomial $H$ has trace $-\sum_x\eta(H(x))-\ind{2\mid\deg H}\eta(\operatorname{lc}H)$. The local-unit convention in \eqref{eq:trace} is necessary when square factors or poles are removed. The boundary count is explicit: the fibers over $a,-a,b,-b$ each contain four geometric points, the fibers over $D/2,-D/2$ each contain two (one coordinate is zero), and there are two geometric points at infinity. Hence at most $4\cdot4+2\cdot2+2=22$ geometric points are deleted; only the rational ones enter the correction in \eqref{eq:trace}. At a rational boundary point $P$, if $v_P(f_J)$ is odd then the normalized double cover has one point above $P$ and we set $\eta_P(f_J)=0$; if $v_P(f_J)$ is even, the two-point/zero-point alternative is determined by the quadratic character of the leading local unit. This makes \eqref{eq:trace} an exact identity, including zeros and poles created or removed when square factors are cancelled. By the Weil--Serre bound (see also \cite{Stichtenoth}), $|T_J|\le g_Jm_q$.

\begin{theorem}\label{thm:asymp}
For generic $u$, append the identically zero frequency $\omega_6$ for a uniform index range. Then
\begin{equation}\label{eq:asymp}
 (\omega_0,\ldots,\omega_6)=\frac{q(q-1)}{2048}\boldsymbol K_{e,AB}+O(q^{3/2}),
\end{equation}
with an absolute, uniform componentwise error and with the vectors in Table~\ref{tab:main}.
\end{theorem}
\begin{table}[htbp]\centering
\begin{tabular}{rr|rrrrrrr}\toprule
$e$&$AB$&$K_0$&$K_1$&$K_2$&$K_3$&$K_4$&$K_5$&$K_6$\\\midrule
$-1$&$1$&698&824&380&120&26&0&0\\
$-1$&$-1$&710&780&436&96&22&4&0\\
\bottomrule\end{tabular}
\caption{Generic spectrum main-term numerators, with common denominator $2048$.}\label{tab:main}
\end{table}
\begin{proof}
The empty-product terms of \eqref{eq:exact} give $K_i=\sum_{\alpha,\beta}2^{8-r}c_i(\alpha,\beta,\varnothing)$, up to bounded corrections. Formula \eqref{eq:signrule} gives the entries of the table by summing over all sign vectors; no probabilistic independence is assumed. For reproducibility, the following loop specifies the entire calculation of the main terms: initialize $K_i=0$; for each of the four twist pairs and each of its $2^r$ sign vectors, add $2^{8-r}$ to both entries $K_{M_+}$ and $K_{M_-}$. Every nonempty term is $O(\sqrt q)$ by Lemma~\ref{lem:div} and \eqref{eq:trace}; the number and weights of the terms are bounded independently of $q,u$. Multiply by $(q-1)/2048$ to obtain \eqref{eq:asymp}. The table satisfies both $\sum_iK_i=2048$ and $\sum_i iK_i=2048$.
\end{proof}
For generic parameters the support lies in $0,\ldots,5$ by Lemma~\ref{lem:max}. Hence only $\omega_2,\ldots,\omega_5$ need to be evaluated; the other two follow from
\begin{equation}\label{eq:moments}
 \omega_0=\sum_{i=2}^5(i-1)\omega_i,\qquad
 \omega_1=q(q-1)-\sum_{i=2}^5i\omega_i.
\end{equation}

\subsection{Elementary identities for quadratic character sums}\label{sec:traceidentities}
For a square-free nonconstant $H\in\F_q(X)$, write $\Tr(H)$ for the trace of the corresponding double cover of $\mathbb P^1$. We use the same notation on a rational conic. If a conic product is invariant under $w\mapsto-w$, write it as $H(z)$ and put $Q_z=(2D-\alpha z^2)/\beta$. Then
\begin{equation}\label{eq:doublequotient}
 \Tr(\C_{\alpha,\beta},H(z))=\Tr(H)+\Tr(Q_z H).
\end{equation}
If it is invariant under both root flips, it is a function $H(t)$, and with $Q_+=(D+2t)/\alpha$ and $Q_-=(D-2t)/\beta$ one obtains
\begin{equation}\label{eq:fourquotient}
 \Tr(\C_{\alpha,\beta},H(t))=\Tr(H)+\Tr(Q_+H)+\Tr(Q_-H)+\Tr(Q_+Q_-H).
\end{equation}
These identities are the trace decompositions for multiquadratic covers of a rational base. Equivalently, one can count over unramified fibers by the multiplicities $1+\eta(Q_z)$ or $(1+\eta(Q_+))(1+\eta(Q_-))$ and extend the equality to all places by the local-unit convention. Square factors are removed before taking the smooth-model traces; in the stated generic nonempty product decompositions the participating covers are geometrically connected. In particular, for a square-free polynomial $K$ for which $K(X^2)$ is square-free, $\Tr(K(X^2))=\Tr(K(X))+\Tr(XK(X))$.

On the double-square conic a product invariant under $z\leftrightarrow w$ can likewise be written in $X=z+w$, since $zw=(X^2-2D)/2$. The second quadratic factor for the quotient is $4D-X^2$, from $(z-w)^2=4D-X^2$. These identities reduce the degrees of many products without requiring a rational parametrization for every individual curve.

\begin{lemma}\label{lem:elementary2}
For $d\ne0$ and nonsingular cubics,
\begin{equation}\label{eq:elem2}
 \Tr(X(X^2+cX+d))=\Tr(X(X^2-2cX+c^2-4d)).
\end{equation}
\end{lemma}
\begin{proof}
For $x\ne0$, set $s=x+d/x$. Then $\eta(x(x^2+cx+d))=\eta(s+c)$, and the number of preimages of $s$ is $1+\eta(s^2-4d)$. Thus
\[
 \sum_x\eta(x(x^2+cx+d))=\sum_s\eta((s+c)(s^2-4d)),
\]
since $\sum_s\eta(s+c)=0$. Translating $s+c$ proves the identity. Multiplying both cubics by the same nonzero constant gives the corresponding twisted identity as well.
\end{proof}
For the untwisted conic $\C_{1,1}$, write $T_J$ for the smooth projective trace of the product of the functions indexed by $J$ in the order of \eqref{eq:blocks}. All occurrences of $T_J$ below use this convention.
\begin{proposition}\label{prop:elliptic}
For generic parameters, $T_{13}=T_{15}$. Moreover, put
\[
 H_a(X)=\frac{(X+b)(X^2-a(u-3))}{8},\quad
 H_b(X)=\frac{(X-a)(X^2-b(u+3))}{8},
\]
\[
 P_a(t)=-\frac{(t^2-a^2)(D+2t)}4,\qquad P_b(t)=-\frac{(t^2-b^2)(D+2t)}4.
\]
Then
\begin{equation}\label{eq:isog}
 \Tr(P_a)=A\Tr(H_a),\qquad \Tr(P_b)=eB\Tr(H_b).
\end{equation}
\end{proposition}
\begin{proof}
For the first identity, homogenize the conic as $z^2+w^2-2Dh_0^2=0$. Scaling the covering coordinate by 2, the two genus-one curves are intersections with $Y^2-(z-ah_0)(z-bh_0)=0$ and $Y^2-(z-ah_0)(w+bh_0)=0$, respectively. Let $M_0$ denote the matrix of the conic equation in the four coordinates and $M_1$ that of the second quadric. In both cases
\[
 \det(M_0+tM_1)=-t(t^2-Dt+2D).
\]
The discriminant of the quadratic factor is $D(D-8)\ne0$. In the pencil the singular members have rank three. A rank-three quadric in $\mathbb P^3(\F_q)$ has $q^2+q+1$ points; a nonsingular member has $q^2+q+1+q\eta(\det M)$ points. Double counting incident point--pencil-member pairs gives the trace of the intersection as $-\sum_t\eta(\det(M_0+tM_1))$, including the singular member at infinity as zero. The two traces agree.

For \eqref{eq:isog}, translate $Y=X+b$ in $H_a$, using $b^2-a(u-3)=4$. The result is $Y(Y^2-2bY+4)/8$. Lemma~\ref{lem:elementary2} gives the same trace as $J_a(X)/8$, where $J_a=X(X+2a)(X+2(u-3))$ (equivalently use the common quadratic twist). Substitution $t=-D/2-aX/4$ gives $P_a(t)=a^3J_a(X)/128$. Hence the trace factor is $A$. Translating $Y=X-a$ in $H_b$ and using $a^2-b(u+3)=4$ gives $J_b=X(X-2b)(X-2(u+3))$. The change $t=-D/2+bX/4$ gives $P_b(t)=-b^3J_b(X)/128$, proving the second relation. All cubics are square-free in the generic domain: the source parameters have $d=4\ne0$ and $c^2-4d$ equals $4a(u-3)$ or $4b(u+3)$, respectively, so the two applications of Lemma~\ref{lem:elementary2} are valid.
\end{proof}
In particular, the traces on the right in \eqref{eq:isog} inherit the congruence of the fully split cubics on the left: $\Tr(P_a),\Tr(P_b)\equiv q+1\pmod4$. This follows because their elliptic curves have four rational two-torsion points.

\section{Highest-frequency lower bounds}\label{sec:bounds}
\subsection{A short four-solution certificate}
Suppose $e=-1,AB=1$. On $\C=\C_{1,1}$ number the eight functions in \eqref{eq:blocks} consecutively; use $T_{j_1\cdots j_k}$ for their product trace. The two patterns
\[
 \boldsymbol s_1=(-,-,+,+,-,+,+,-),\qquad
 \boldsymbol s_2=(-,+,+,-,+,+,-,-)
\]
produce four solutions for either value of $A=B$. To see their origin, the first pattern gives $(n_R,n_S)=(2,1)$ and $(H_1,H_2,H_3,H_4)=(-A,-A,-B,-B)$, while the second gives $(1,2)$ and $(A,A,B,B)$. Thus precisely one linear branch is valid in each case. These are sufficient patterns, not the entire four-solution projector. Let $\Psi_4=\sum_{l=1}^2\prod_{j=1}^8(1+s_{l,j}\eta(f_j))$. On ordinary points it counts a subset of the four-solution values, with weight 256 per point. In fact this short projector vanishes on every deleted affine fiber. For an endpoint, a zero character places no restriction in a product projector, but every nonzero character must match the prescribed sign. The following contradictions therefore exclude both patterns (in either root ordering).
\begin{center}\small
\begin{tabular}{c p{.36\linewidth} p{.36\linewidth}}\toprule
$t$ & First pattern & Second pattern \\\midrule
$a$ & $S_+S_-=1$ has the wrong sign. & The nonzero $R$ root forces $A=-1$; the shifted $S$ product forces $A=1$. \\
$b$ & The nonzero $S$ root requires $B=1$, contrary to the shifted $R$ product. & The zero $S$ root has shifted value $1$. \\
$-b$ & The nonzero shifted $R$ value and the unshifted $S$ product require opposite signs of $-A$. & The same two inconsistent requirements are reversed. \\
$-a$ & The nonzero shifted $S$ value forces $A=-1$, but the unshifted $R$ product forces $A=1$. & The $S$ root $-1$ has the wrong character. \\\bottomrule
\end{tabular}
\end{center}
On a discriminant-zero fiber the repeated mixed root has equal unshifted and shifted characters since $A=B$. Each pattern either requires opposite signs on a repeated pair or requires opposite unshifted and shifted signs; hence both vanish. There are no rational points at infinity when $e=-1$. Thus the short projection gives a lower certificate without any boundary term.

Combining root flips and the signed exchange gives the following exact short expression:
\begin{equation}\label{eq:R4}
\begin{split}
 \sum_{P\in\C(\F_q)}\Psi_4(P)&=2(q+1)-\mathcal R_4,\\
 \mathcal R_4={}&-8T_{13}+4T_{1234}-4T_{1256}+8T_{2356}-2T_{3456}\\
 &+8T_{1357}+8T_{1267}-8T_{2367}-2T_{1278}-8T_{123457}+2T_{12345678}.
\end{split}
\end{equation}
The coefficients can equivalently be obtained by taking the signed orbit sums of $\prod_{j\in J}s_{1,j}+\prod_{j\in J}s_{2,j}$. The weighted genus sum is $8+132+40+14=194$. Write $\mathcal Q_4=\mathcal R_4/2$; its weighted genus budget is $97$. The projection yields the following lower bound, with a ceiling using the integral row count.
\begin{theorem}\label{thm:four}
If $u$ is generic, $e=-1$, and $AB=1$, then
\begin{equation}\label{eq:fourbound}
 \omega_4\ge(q-1)\max\left\{0,\left\lceil\frac{q+1-97m_q}{512}\right\rceil\right\}.
\end{equation}
The preliminary sufficient cutoff is $q\ge37539$; Section~\ref{sec:integer} will lower it.
\end{theorem}
\begin{proof}
Use $1024N_4(u)\ge\sum\Psi_4$, \eqref{eq:R4}, and Lemma~\ref{lem:div}. The inequality $q+1>97\lfloor2\sqrt q\rfloor$ holds for all integers $q\equiv3\pmod4$ with $q\ge37539$: check $37539\le q<37637$ and then use $q+1>194\sqrt q$. Apply Lemma~\ref{lem:max}.
\end{proof}

\subsection{Five solutions in the opposite-square-class layer}
Suppose $AB=-1$ and $e=-1$. Outside the boundary, five solutions occur precisely when both linears and one mixed pair are valid and the other mixed branch contributes one root. In the double-square conic the two sign patterns are
\[
(-,+,+,-,+,+,-,-),\quad (+,-,-,+,+,+,-,-)\quad (A=1),
\]
\[
(-,-,+,+,-,+,+,-),\quad(-,-,+,+,+,-,-,+)\quad(A=-1).
\]
For $A=1,B=-1$, the two valid $S$ roots force $H_2=1,H_3=-1$. Validity of both linears then requires $H_1=1,H_4=-1$, which forces opposite signs in each $R$ pair of characters. Exactly one $R$ root is valid, with two possible orderings, giving the first two patterns. For $A=-1,B=1$ interchange the roles of the mixed branches: the valid $R$ pair forces $H_1=1,H_4=-1$, and the two linears require $H_2=1,H_3=-1$, giving the last two patterns. This explains why both mixed discriminants must be nonzero squares for an ordinary five-solution fiber. Let $\Pi_5$ be half the sum of their two eight-character projectors. Its constant coefficient is one. Let $\mathcal Q_5^-=\sum_{J\ne\varnothing}w_JT_J$ be the nonconstant signed trace combination after orbit reduction. Since $T_J$ is minus the complete affine character sum on $\C_{1,1}$, the complete sum of $\Pi_5$ is $q+1-\mathcal Q_5^-$, not $q+1+\mathcal Q_5^-$. Applying the signed orbit rule to the projection gives the following table (each coefficient is computed by summing the two sign monomials and dividing by two):
\begin{center}\begin{tabular}{crr}\toprule Genus&Number&Sum of absolute weights\\\midrule 1&3&8\\3&18&50\\5&11&32\\7&3&5\\\midrule Total&35&95\\\bottomrule\end{tabular}\end{center}
The raw budget is therefore $8+3\cdot50+5\cdot32+7\cdot5=353$. The projection uses all subset sizes, not just even sizes; the exchange carries sign $(-1)^{|J|}$. For a representative $J$, sum the two monomials with factor $1/2$ over its signed orbit, as in Section~\ref{sec:projection}. For example, the orbit of $13$ consists of $13,24,57,68$, and its four contributions are each $-1$, giving $w_{13}=-4$. A representative fixed by a negative signed stabilizer contributes zero. Thus $|\mathcal Q_5^-|\le353m_q$. Table~\ref{tab:fivecoeff} records all 35 nonzero coefficients; the notation $J$ lists the indices of its factors in the original order. At $t=a,-b,b,-a$, substituting the nonzero candidate roots into the prescribed patterns excludes all contributions. For $A=1$, at $t=a$ the zero $R$ root has shifted value 1 and therefore the other root $-a$ would have to be a square, which it is not. At $t=-b$, the root $-1$ in the $R$ pair forces the other shifted value $-b$ to be a nonsquare, which it is not. At $t=b$ the nonzero $S$ root $b$ is a nonsquare, and at $t=-a$ the root $-1$ is a nonsquare; both contradict the prescribed $S$ signs. For $A=-1$, at $t=a$ the other $R$ root $-a$ is a square, and at $t=-b$ the other shifted value $-b$ is a nonsquare, contradicting the required $R$ pair. At $t=b$ and $t=-a$, the $R$ shifted product $-b$ and unshifted product $a$, respectively, are nonsquares, again excluding that pair. At a discriminant-zero fiber the mixed block with opposite root signs contributes zero. The remaining axis contains at most two points and exists only when $h=-1$ (since $AB=-1$). Put
\[
 c=\eta(a(u-3)),\qquad d=\eta(b(u+3)).
\]
If $A=1$, the possible axis is $w=0$, $t=D/2$. The two $R$ products in \eqref{eq:products} have characters $-c,-d$ there, so the opposite-root pattern requires $c=d=1$. If $A=-1$, the analogous axis is $z=0$, $t=-D/2$, with the two $S$ products of characters $-d,-c$. Each point contributes at most 128 to $\Pi_5$. Thus the total unwanted contribution is at most
\begin{equation}\label{eq:fiveboundary}
 b_5=256\ind{h=-1,\ c=d=1}.
\end{equation}
There are no rational points at infinity. Every ordinary valid fiber contributes $512$ to the normalized projector. We consequently have
\begin{equation}\label{eq:fiveprojection}
 512N_5(u)\ge q+1-\mathcal Q_5^- - b_5.
\end{equation}
\begin{table}[htbp]\centering\small
\begin{tabular}{rrr@{\qquad}rrr@{\qquad}rrr}\toprule
$J$&$w_J$&$g_J$&$J$&$w_J$&$g_J$&$J$&$w_J$&$g_J$\\\midrule
$1$&$2A$&$1$&$237$&$-4A$&$3$&$12347$&$-2A$&$5$\\
$3$&$-2A$&$1$&$1234$&$2$&$3$&$12357$&$4A$&$5$\\
$13$&$-4$&$1$&$1256$&$-2$&$3$&$13457$&$-4A$&$5$\\
$123$&$-2A$&$3$&$2356$&$4$&$3$&$12367$&$-4A$&$5$\\
$134$&$2A$&$3$&$3456$&$-1$&$3$&$13467$&$4A$&$5$\\
$125$&$-2A$&$3$&$1357$&$4$&$3$&$12567$&$2A$&$5$\\
$135$&$-4A$&$3$&$1267$&$4$&$3$&$12378$&$2A$&$5$\\
$235$&$4A$&$3$&$2367$&$-4$&$3$&$123457$&$-4$&$5$\\
$345$&$-2A$&$3$&$1278$&$-1$&$3$&$1234567$&$-2A$&$7$\\
$156$&$-2A$&$3$&$12345$&$2A$&$5$&$1234578$&$2A$&$7$\\
$127$&$2A$&$3$&$12356$&$2A$&$5$&$12345678$&$1$&$7$\\
$137$&$4A$&$3$&$13456$&$-2A$&$5$&&&\\
\bottomrule\end{tabular}
\caption{The complete signed coefficients of $\mathcal Q_5^-$ before quadratic quotient reductions.}\label{tab:fivecoeff}
\end{table}
\subsection{Quadratic-fiber identities}\label{subsec:fibers}
We first record the finite-field identity underlying the additional cross-order cancellations and the alternative models used in Section~\ref{sec:integer}. Throughout the identities in this subsection, the characteristic is odd. Trace identities are stated for square-free models, with the local-unit convention at infinity of Section~\ref{sec:projection}.
\begin{lemma}[Quadratic norm--trace identity]\label{lem:normtrace}
For $s,n\in\F_q$,
\begin{equation}\label{eq:normtrace}
 \sum_{z^2-sz+n=0}\eta(z)=\sum_{y^2=n}\eta(s+2y),
\end{equation}
where each sum is over rational roots, with a repeated root counted once. In particular, if $x^2-tx+d=0$ and $z=c+lx$ with $l\ne0$, one may use $s=2c+lt$ and $n=c^2+clt+l^2d$. The identity may be multiplied by any weight depending only on the fiber parameter.
\end{lemma}
\begin{proof}
If $n=0$, both sums equal $\eta(s)$. If $n$ is a nonsquare, the right side is empty and any two rational roots on the left have opposite characters. Otherwise write $n=r^2\ne0$. For a nonzero root $z$,
\[
 (z\pm r)^2/z=s\pm2r.
\]
When both roots are rational and distinct, both characters on the right equal that of either root. For a repeated root one of the right-hand arguments vanishes and the other has the required character. When the left side has no rational roots, $(s+2r)(s-2r)=s^2-4n$ is a nonsquare, so the right side is zero. The assertion about the affine weight follows by Vieta's formulas.
\end{proof}
\begin{lemma}[Reciprocal fibers]\label{lem:reciprocal}
Let $G$ be monic of degree $m\ge1$, $c,d\ne0$, and $\epsilon\in\{0,1\}$. Suppose
\[
 P(X)=cX^{m+\epsilon}G(X+d/X)
\]
is square-free. If $m+\epsilon$ is even, then
\begin{equation}\label{eq:rec-even}
 \Tr(P)=\Tr(cG(T))+\Tr(c(T^2-4d)G(T)).
\end{equation}
If $m+\epsilon$ is odd and $d=r^2$, then
\begin{equation}\label{eq:rec-odd}
 \Tr(P)=\Tr(c(T+2r)G(T))+\Tr(c(T-2r)G(T)).
\end{equation}
If $m+\epsilon$ is odd and $\eta(d)=-1$, then $\Tr(P)=0$.
\end{lemma}
\begin{proof}
For $X\ne0$ set $T=X+d/X$. In the even case the multiplicity is $1+\eta(T^2-4d)$; in the odd case the weighted multiplicity is given by \eqref{eq:normtrace} with $s=T$, $n=d$. These give the stated affine sums. The boundary at $X=0,\infty$ is zero for $\epsilon=1$ and is $\eta(c)(1+\eta(d)^m)$ for $\epsilon=0$. This equals the sum of the infinity contributions of the two polynomials on the right in the respective cases. For nonsquare $d$ in the odd case the involution $X\mapsto d/X$ reverses the character of the integrand on $\F_q^*$, and the boundary contribution is zero. This proves all three identities.
\end{proof}
\begin{lemma}[Weighted reciprocal transfer]\label{lem:weightedrec}
Let $G$ be monic of even degree $m\ge2$ and $c,l,d\ne0$. If the two models below are square-free, then
\begin{equation}\label{eq:weightedrec}
\begin{split}
 &\Tr\big((c+lX)X^mG(X+d/X)\big)\\
 &\quad=\Tr\left(\frac{(Y+c)^2-l^2d}{c}
 G\left(\frac{Y^2-c^2-l^2d}{cl}\right)\right).
\end{split}
\end{equation}
\end{lemma}
\begin{proof}
For $X\ne0$ put $T=X+d/X$ and apply Lemma~\ref{lem:normtrace} to the weight $c+lX$. The new fiber is $Y^2=c^2+clT+l^2d$, so $T=(Y^2-c^2-l^2d)/(cl)$ and $2c+lT+2Y=((Y+c)^2-l^2d)/c$. This proves equality of the sums over $X\ne0$ and over all $Y$. The omitted value at $X=0$ has character $\eta(c)$, equal to the infinity contribution of the even-degree polynomial on the right since $m$ is even.
\end{proof}

\subsection{Cross-order cancellations in the highest-frequency projections}
The following identities improve the preceding budget. All three admit elementary proofs using quadratic fibers. Put
\begin{align*}
 P_1(t)&=(t-a)(t+b)(D^2-4t^2),&
 H_1(X)&=(X^2+2aX+4a)(X^2-2bX-4b),\\
 P_2(t)&=-(t-a)(t-b)(D^2-4t^2),&
 H_2(X)&=(X^2-2uX+4)^2-4(X-2u)^2,\\
 P_3(t)&=(t^2-a^2)(t^2-b^2)(D+2t),&
 H_3(X)&=(4D-X^2)H_1(X).
\end{align*}
\begin{proposition}\label{prop:crossorder}
For generic parameters and $j=1,2,3$,
\begin{equation}\label{eq:crossorder}
 \Tr(P_j)=\eta(-D)\Tr(H_j).
\end{equation}
\end{proposition}
\begin{proof}
For $H_1$, the translation $Y=X+2$ gives $(Y^2-2aY+4)(Y^2+2bY+4)$. The substitution $s=(Y+4/Y)/2$ gives $4Y^2(s-a)(s+b)$ and the quadratic extension with discriminant $s^2-4$. The genus-zero term has trace zero, so $\Tr(H_1)=\Tr((s-a)(s+b)(s^2-4))$. The substitution $t=-D/s$ in $P_1$ gives this polynomial multiplied by $-D^3/s^4$. For $H_2$, translating $Y=X-2u$ instead gives $(Y^2+2aY+4)(Y^2+2bY+4)$, and the same two substitutions prove the second identity with $(s+a)(s+b)(s^2-4)$.

For the third identity note that
\[
 P_3(X)=(D+2X)X^2\big((X+D/X)^2-4u^2\big).
\]
Apply Lemma~\ref{lem:weightedrec} with $c=d=D$, $l=2$, and $G(T)=T^2-4u^2$. After replacing its new variable by $-2Y-D$, the resulting model is
\[
 \widehat P_3(Y)=\frac4D(Y^2-D)(Y^2+DY+bD)(Y^2+DY-aD).
\]
Thus $\Tr(P_3)=\Tr(\widehat P_3)$ by a finite-field character identity. Substituting $Y=2D/X$ gives $\widehat P_3(2D/X)=-4D^3H_3(X)/X^6$, proving the last identity, including the twist. This recovers the trace relation associated with a Richelot transformation (cf. \cite[Proposition 7]{Kunz}) without constructing a genus-two isogeny. The purpose of the weighted reciprocal transfer is to compare sums over the same finite-field fibers: the quadratic root multiplicity is explicit, and the product of the weights at the two roots gives the required character on the quotient. Thus the argument proves the equality of complete traces, including the twist and boundary places, directly. It does not require finding an isogeny map or identifying the kernel of a Jacobian homomorphism.
\end{proof}
The identities contribute to the weighted traces as follows. Equation \eqref{eq:fourquotient} produces $\Tr(P_1)$ in $T_{1234}$ and $\Tr(P_2)$ in $T_{1256}$. The diagonal and antidiagonal quotients of $T_{2367}$ and $T_{1357}$ produce $\Tr(H_1)+\Tr(H_3)$ and $\Tr(H_2)+\Tr((4D-X^2)H_2)$, respectively: the corresponding products on the quotient line are $H_1/64$ and $H_2/64$. The two cubic-discriminant factors in the fourfold quotient of $T_{12345678}$ give two equal copies of $\Tr(P_3)$ by $t\mapsto-t$. The constant factors in these statements are squares. The signed weights of the relevant terms are given in Table~\ref{tab:cancelweights}; they follow from the same projection coefficient rule used in Section~\ref{sec:bounds}.
\begin{table}[htbp]\centering\small
\begin{tabular}{cr|cr|cr}\toprule
$J$&$w_J$&$J$&$w_J$&$J$&$w_J$\\\midrule
1234&2&2367&$-4$&1256&$-2$\\
1357&4&12345678&1&13456&$-2A$\\
12378&$2A$&&&&\\\bottomrule\end{tabular}
\caption{The weights entering the cross-order trace reductions.}\label{tab:cancelweights}
\end{table}
Here $AB=-1$ and $e=-1$, hence $\eta(-D)=1$. The first two pairs of elliptic traces in \eqref{eq:crossorder} each save $4m_q$ in the absolute-weight bound; the genus-two pair saves $8m_q$. This gives budget $337$.

\begin{proposition}[Additional genus-two cancellation]\label{prop:newcancel}
With $H_2,P_a,P_b$ as above, put $K=(4D-X^2)H_2(X)/64$. Then
\begin{equation}\label{eq:newcancel}
 \Tr(K)=\eta(-D)\big(\Tr(P_a)+\Tr(P_b)\big).
\end{equation}
\end{proposition}
\begin{proof}
The translation $X=Y+2u$ gives
\[
 K(Y+2u)=-\frac{(Y^2+2aY+4)(Y^2+2bY+4)(Y^2+4uY+4)}{64}.
\]
Lemma~\ref{lem:reciprocal}, with $d=4$ and the fiber variable scaled by $2$, gives $\Tr(K)=\Tr(L_+)+\Tr(L_-)$, where
\[
 L_\pm(Z)=-(Z+a)(Z+b)(Z+2u)(Z\pm2).
\]
The identities
\begin{align*}
 t^4L_+(-a-D/t)&=-4ab^3P_a(t),\\
 (t+2b/a)^4 L_-\left(-a-\frac{b^2(u+3)}{at+2b}\right)
 &=-\frac{4b^3(u+3)^2}{a}P_b(t)
\end{align*}
are obtained by multiplying the four linear factors. Both multipliers have character $\eta(-D)$. The transformations are projective substitutions, so the equality includes all boundary terms. This proves \eqref{eq:newcancel}.
\end{proof}
To track the coefficients, denote a quotient term by $T_{J.k}$, with the quotient indexing specified in Section~\ref{sec:integer}. In the five-solution layer the relevant combination is
\begin{align}
 &4T_{1357.1}-2A(T_{125.0}+T_{156.0})\notag\\
 &\qquad-T_{3456.1}-T_{3456.2}-T_{1278.1}-T_{1278.2}=0.\label{eq:seven}
\end{align}
Indeed, $T_{1357.1}=\Tr(K)$, $T_{125.0}=\Tr(H_a)$, $T_{156.0}=\Tr(H_b)$, and the two terms $1278.1,1278.2$ (respectively $3456.1,3456.2$) equal $\Tr(P_a)$ (respectively $\Tr(P_b)$). For the paired terms one may use $t\mapsto-t$. By \eqref{eq:isog}, $eB=A$ and $\eta(-D)=1$, so \eqref{eq:seven} follows from \eqref{eq:newcancel}. The seven terms have total weighted genus $4\cdot2+2\cdot2+4\cdot1=16$. In the four-solution layer, the same identity instead replaces $4\Tr(K)-2\Tr(P_a)-2\Tr(P_b)$ by $-6\Tr(P_a)-6\Tr(P_b)$, preserving budget $12$ but allowing stronger integer bounds.

There are two additional vanishings. Write $r_0=b(u+3)$, $s_0=a(u-3)$, and
\[
 G=(X-a)(X-b)(X+b)(X^2-r_0),\qquad
 \widetilde G=(X-a)(X-b)(X+a)(X^2-s_0).
\]
One has
\[
 G(Y+b)=Y(Y^2+2(b-1)Y-4b)(Y^2+2bY-4b),
 \qquad \widetilde G(X)=-G_{-u}(-X).
\]
For $AB=-1$ the reciprocal parameter $-4b$ has character $A$. Hence Lemma~\ref{lem:reciprocal} gives zero traces for $A=-1$, saving a further eight weighted genus units. When $A=1$, write $r^2=-b$ and $s^2=a$. The models $-G/32$ and $-\widetilde G/32$, which are $13456.0$ and $12378.0$, respectively, have traces equal to the sums of the traces of
\begin{align*}
 &-\frac{(T\pm4r)(T+2(b-1))(T+2b)}{32},\\
 &\phantom{-}\frac{(T\pm4s)(T-2(a+1))(T-2a)}{32},
\end{align*}
respectively (sum over both signs in each line). All these cubics split completely. We shall use the latter observation for the integer refinement.

\paragraph{Budget ledger.}
The quotient formulas split a raw trace into lower-genus traces with the same total genus; they do not by themselves reduce the weighted budget. Reduction occurs when equal or twisted traces have opposite signed weights, or when a trace vanishes. The indexing $J.k$ and the full deterministic list of replacements are given in Section~\ref{sec:integer}. Table~\ref{tab:budget-ledger} summarizes the calculation, so that the final estimates can be recovered without inferring cancellations from the model table.
\begin{table}[htbp]\centering\small
\begin{tabular}{p{.60\linewidth}rr}\toprule
Operation & $A=1$ & $A=-1$ \\\midrule
Raw signed orbit sum (Table~\ref{tab:fivecoeff}) &353&353\\
Quadratic quotients (genus preserved) &353&353\\
Two elliptic cancellations and one genus-two cancellation ($4+4+8$) &337&337\\
Seven-slot cancellation \eqref{eq:seven} ($16$) &321&321\\
Vanishing of $13456.0,12378.0$ ($8$ if $A=-1$) &321&313\\
Equal-trace split representatives and same-sign merges &321&313\\\bottomrule
\end{tabular}
\caption{Five-solution weighted genus budget after successive exact reductions. The four residual genus-five terms contribute $80$ to each final budget.}\label{tab:budget-ledger}
\end{table}
\subsection{Joint Kummer reduction of the four genus-five terms}\label{subsec:joint-kummer}
The four genus-five terms left in the five-solution projection admit an exact common intermediate-cover representation. We record its rank-one decomposition and the full conductor, including the points at infinity. The resulting bound does not improve the separate genus-five estimates; the representation is not a rational constant-coefficient identity among the trace functions considered later in Section~\ref{subsec:rigidity}.

Throughout this subsection $u$ is generic; the application to the five-solution projection also assumes $AB=-1$. Retain the parameters $r_0=b(u+3)$ and $s_0=a(u-3)$ introduced above. To distinguish the Kummer branch parameter from the character sign $c$ in \eqref{eq:fiveboundary}, put
\begin{align*}
 c_{\mathrm K}&=2u^2-2=r_0+s_0+4,\\
 \ell_1(t)&=t-c_{\mathrm K},&\ell_2(t)&=t-r_0-4,&\ell_3(t)&=t-s_0-4.
\end{align*}
Thus $r_0+4=a^2$ and $s_0+4=b^2$. The four residual factors in the transferred genus-five models are
\begin{align*}
 R_{57}(X)&=\frac{X(u+X-1)(u+X+3)Q_1(X)Q_2(X)}{512},\\
 R_{67}(X)&=-\frac{X(u+X-1)(u+X+3)Q_1(X)Q_3(X)}{512},\\
 R_{457}(X)&=\frac{X(u+X-3)(u+X+1)Q_4(X)Q_5(X)}{512},\\
 R_{467}(X)&=-\frac{X(X-u-1)(X-u+3)Q_4(X)Q_5(X)}{512},
\end{align*}
where
\begin{align*}
 Q_1&=X^2+2(1-u)X-u^2-2u+3,\\
 Q_2&=X^2+2(u-1)X+u^2+2u-3,\\
 Q_3&=X^2+2(1-u)X+u^2+2u-3,\\
 Q_4&=X^2-2(u+1)X-u^2+2u+3,\\
 Q_5&=X^2+2(u+1)X+u^2-2u-3.
\end{align*}
The conic-transfer identity \eqref{eq:conictransfer}, including its parametrization and the square multiplier $X^{|J|+1}$ described there, gives $T_J=\Tr(P_J)$ for the four slots. In order $12357,12367,13457,13467$, the unpaired factor is respectively $f_3,f_3,f_1,f_1$ after choosing the coordinate with one unpaired factor (the other factors in that coordinate occur in pairs). The resulting polynomial factorizations, with constants retained, are
\[
 P_{12357}=\mathcal A R_{57},\quad P_{12367}=\mathcal A R_{67},\quad
 P_{13457}=\mathcal B R_{457},\quad P_{13467}=\mathcal B R_{467},
\]
with $\mathcal A=(X^2+r_0)^2-4s_0X^2$ and $\mathcal B=(X^2+s_0)^2-4r_0X^2$. For $\rho\ne0$ set $\tau_\rho(X)=\frac14(X+\rho/X)^2$. Use $\rho=r_0$ for $R_{57},R_{67}$ and $\rho=s_0$ for $R_{457},R_{467}$, and let
\[
 \mathcal U_{\rho,R}(t)=\sum_{\epsilon,\delta=\pm1}
 \eta\!\left(R(\epsilon\sqrt t+\delta\sqrt{t-\rho})\right),
\]
where the sum is defined to be zero if either $t$ or $t-\rho$ is a nonsquare. If both are squares (zero allowed), choose their square roots in $\F_q$; repeated points at ramified fibers are counted with multiplicity. This convention makes the expression defined on all of $\F_q$ and independent of the root choices. Indeed, $(\epsilon\sqrt t+\delta\sqrt{t-\rho})(\epsilon\sqrt t-\delta\sqrt{t-\rho})=\rho$. Hence for $X=\epsilon\sqrt t+\delta\sqrt{t-\rho}$ we have $X\ne0$ and $X+\rho/X=2\epsilon\sqrt t$, so $\tau_\rho(X)=t$. Conversely, every rational solution has $(X+\rho/X)^2=4t$ and $(X-\rho/X)^2=4(t-\rho)$, and hence is of the displayed form. The number of distinct points is $(1+\eta(t))(1+\eta(t-\rho))$. Each occurs with the same multiplicity. As the quartic factor equals $4X^2(t-\lambda)$ on this fiber, the exact four-fiber formula is
\begin{equation}\label{eq:joint-fiber}
 \sum_{X\ne0}\eta\!\left(((X^2+\rho)^2-4\lambda X^2)R(X)\right)
 =\frac14\sum_{t\in\F_q}(1+\eta(t))(1+\eta(t-\rho))\eta(t-\lambda)\mathcal U_{\rho,R}(t).
\end{equation}

For each of the four pairs $(\rho,R)$ define
\begin{align*}
 S^+_{57}&=\frac{r_0^2(u+X-1)(u+X+3)Q_2}{256X^2},\quad
 S^+_{67}=\frac{r_0^2(u+X-1)(u+X+3)Q_3}{256X^2},\\
 S^+_{457}&=\frac{s_0^2(u+X-3)(u+X+1)Q_5}{256X^2},\quad
 S^+_{467}=\frac{s_0^2(X-u-1)(X-u+3)Q_5}{256X^2},\\
 S^-_{57}&=S^-_{67}=\frac{r_0^2Q_1}{128X},\quad
 S^-_{457}=S^-_{467}=\frac{s_0^2Q_4}{128X}.
\end{align*}
Direct multiplication gives the rational-function identities
\begin{align}
 R(X)R(-X)&=-\frac{X^8}{4096}\ell_1(t)\ell_2(t)\ell_3(t),\notag\\
 R(X)R(\rho/X)&=-\ell_1(t)(S_R^+(X))^2,\notag\\
 R(X)R(-\rho/X)&=\ell_2(t)\ell_3(t)(S_R^-(X))^2,
 \label{eq:joint-norms}
\end{align}
where $t=\tau_\rho(X)$. These identities supply the $V_4=\langle X\mapsto-X,\ X\mapsto\rho/X\rangle$-linearization. To make it arithmetic over $\F_q$, take the genus-one curve
\begin{equation}\label{eq:joint-curve}
 Y_{\mathrm K}:\quad U_0^2=-\ell_1(t),\qquad V_0^2=\ell_2(t),\qquad W_0^2=\ell_3(t).
\end{equation}
The three square classes are independent in $\overline{\F}_q(t)^*/\overline{\F}_q(t)^{*2}$ because their finite zeros are distinct. The cover has degree eight, is branched at $c_{\mathrm K},r_0+4,s_0+4,\infty$, and has genus one by Riemann--Hurwitz. The distinctness and the disjointness from the two finite branch values $0,\rho$ of $\tau_\rho$ follow from $u\notin\{0,\pm1,\pm3\}$. In fact $r_0,s_0,c_{\mathrm K},(u+1)^2,(u-1)^2,0$ are pairwise distinct: the differences reduce to nonzero multiples or products of $u,u\pm1,u\pm3$ and powers of $2$. Let $Z_\rho$ be the smooth projective normalization of the fiber product $\mathbb P^1_X\times_{\tau_\rho,\mathbb P^1_t}Y_{\mathrm K}$ and $\pi_\rho:Z_\rho\to Y_{\mathrm K}$ the induced map. Then $\pi_\rho$ is connected of degree four: no nontrivial quadratic subextension of the $V_4$-cover can lie in the Kummer extension defining $Y_{\mathrm K}$, since their finite branch sets are disjoint.

For completeness, the multipliers realizing the linearization can be written explicitly. In a common algebraic closure of $\F_q(t)$ choose $i^2=-1$, $U^2=\ell_1$, $V^2=\ell_2$, $W^2=\ell_3$, and put
\[
 h_\sigma=\frac{iUVWX^4}{64R},\quad
 h_\tau=\frac{iUS_R^+}{R},\quad
 h_{\sigma\tau}=\varepsilon_R\frac{VWS_R^-}{R},
 \qquad (\varepsilon_{57},\varepsilon_{67},\varepsilon_{457},\varepsilon_{467})=(1,-1,1,-1).
\]
Then $h_g(X)^2=R(gX)/R(X)$, and direct substitution gives
\[
 h_\sigma(\sigma X)h_\sigma(X)=h_\tau(\tau X)h_\tau(X)=1,
 \quad h_\sigma(\tau X)h_\tau(X)=h_\tau(\sigma X)h_\sigma(X)=h_{\sigma\tau}(X).
\]
These identities make the linearization genuine. On the twist \eqref{eq:joint-curve}, set $U=iU_0$; the multipliers become
\[
 h_\sigma=-\frac{U_0V_0W_0X^4}{64R},\quad
 h_\tau=-\frac{U_0S_R^+}{R},\quad
 h_{\sigma\tau}=\varepsilon_R\frac{V_0W_0S_R^-}{R},
\]
which are defined over $\F_q$. On the open subset where $\pi_\rho$ is finite etale and $R$ is nonzero, the rank-four sheaf $\pi_{\rho*}\mathcal L_\eta(R)$ on $Y_{\mathrm K}$ therefore decomposes, by the four idempotents $\frac14(1\pm\sigma)(1\pm\tau)$, into four rank-one sheaves.

We record the conductor calculation, since the genus-one base alone does not give the required coefficient. The numerator polynomials $512R$ are separable in the generic domain; their discriminants, in the order $R_{57},R_{67},R_{457},R_{467}$, are
\begin{align*}
 -2^{27}(u-3)^2(u-1)^{16}(u+1)^3(u+3)^{14},&\\
 -2^{27}u^4(u-3)^2(u-1)^{16}(u+1)^3(u+3)^{14},&\\
 2^{27}(u-3)^{14}(u-1)^3(u+1)^{16}(u+3)^2,&\\
 2^{27}u^4(u-3)^{14}(u-1)^3(u+1)^{16}(u+3)^2.&
\end{align*}
The resultants with $4X^2t-(X^2+\rho)^2$ are
\[
\operatorname{Res}_X(512R,4X^2t-(X^2+\rho)^2)=
\begin{cases}
-4096(u-1)^8(u+3)^8\ell_1(t)^2\ell_2(t)^2\ell_3(t)^2,&\rho=r_0,\\
-4096(u-3)^8(u+1)^8\ell_1(t)^2\ell_2(t)^2\ell_3(t)^2,&\rho=s_0.
\end{cases}
\]
 Here the factor $512$ is essential for the displayed resultant normalization (the resultant for $R$ itself is $512^{-4}$ times this one). Thus the six nonzero roots of each $R$ lie over the three finite branch values of $Y_{\mathrm K}$, and its remaining root $X=0$ and its pole at $X=\infty$ lie over $t=\infty$. The extra quartic has four simple roots over $t=\lambda$ ($\lambda=s_0$ for $\rho=r_0$, and conversely); this is disjoint from the residual roots and from the branch values of $\tau_\rho$. Consequently the four $P_J$ are square-free of degree eleven, with zero character at $X=0$ and at projective infinity. Their traces are exactly the negatives of the sums on the left of \eqref{eq:joint-fiber}. At every finite residual zero, $\tau_\rho$ is unramified and the Kummer base change has ramification index two, making the valuation of $R$ even. For the conductor used below take $\rho=r_0$ and $R=R_{57}$. At $t=\infty$, both the $X$-line cover and $Y_{\mathrm K}$ have ramification index two. Over the geometric completed local field their tame quadratic extensions coincide. On the normalization $Z_{r_0}$ of the fiber product, both projections are therefore unramified above the respective points at infinity. In particular the orders of $R$ at the points lying above $X=0$ and $X=\infty$ remain $1$ and $-7$, respectively. The quadratic character sheaf is ramified at all four points of $Z_{r_0}$ over each of the four geometric points of $Y_{\mathrm K}$ above infinity; inertia acts by $-I$ on the pushforward. The twist by $t-s_0$ is unramified there, since its order on $Y_{\mathrm K}$ is $-2$.
At each of the eight geometric points over $t=0$ and $t=r_0$, the degree-four cover has inertia acting as two transpositions. The residual character sheaf is unramified on the cover there, so precisely two of the four rank-one components ramify, contributing $16+16$. The twist $\mathcal L_\eta(t-s_0)$ makes all four components ramified at each of the eight points above $t=s_0$, contributing $32$. The contribution at infinity is $16$. There are no other ramified points, and the total tame conductor is
\begin{equation}\label{eq:joint-conductor}
 \sum_{\epsilon,\delta=\pm1}b_{\epsilon,\delta}=16+16+32+16=80.
\end{equation}
Each component is geometrically nontrivial because it ramifies above $t=s_0$. On its own maximal lisse open subset of the genus-one base, Grothendieck--Ogg--Shafarevich gives $\dim H_c^1=b_{\epsilon,\delta}$. The finite-order sheaves are pure of weight zero; the Riemann hypothesis for curves bounds each such sum by $b_{\epsilon,\delta}\sqrt q$ (see \cite{Deligne}). Equivalently, extend each trace by zero at its ramified points and sum over the projective base. The total absolute bound for the completed trace sum is $80\sqrt q$.

The exact cross-model identities
\begin{align}
 R_{457}^{(u)}(X)&=-R_{57}^{(-u)}(-X),\\
 R_{467}^{(u)}(X)&=-\left(\frac{X^4}{(u-3)^2(u+1)^2}\right)^2
 R_{67}^{(-u)}\!\left(\frac{s_0}{X}\right)
 \label{eq:joint-cross}
\end{align}
show, because $r_0(-u)=s_0(u)$ and $\eta(-1)=-1$, that
\[
 \mathcal U_{s_0,R_{457}}^{(u)}=-\mathcal U_{r_0,R_{57}}^{(-u)},\qquad
 \mathcal U_{s_0,R_{467}}^{(u)}=-\mathcal U_{r_0,R_{67}}^{(-u)}.
\]
Writing $\Delta_u=\mathcal U_{r_0,R_{57}}-\mathcal U_{r_0,R_{67}}$ and
\[
 S(u)=\sum_{t\in\F_q}(1+\eta(t))(1+\eta(t-r_0))\eta(t-s_0)\Delta_u(t),
\]
the four genus-five block in the original projection is exactly
\begin{equation}\label{eq:joint-block}
 \mathcal B_5=4A(T_{12357}-T_{12367}-T_{13457}+T_{13467})
 =-A(S(u)+S(-u)).
\end{equation}

To bound $S(u)$, exclude the six finite boundary values $0,r_0,s_0,c_{\mathrm K},r_0+4,s_0+4$. On a rational $\tau_{r_0}$-fiber outside these values, the norm identities give
\[
 \mathcal U_{r_0,R_{57}}(t)=
 \eta(R_{57}(X))(1-\eta(\ell_1(t)))
 (1+\eta(\ell_2(t)\ell_3(t))).
\]
Moreover,
\[
 \ell_3(\tau_{r_0}(X))=\frac{Q_2(X)Q_3(X)}{4X^2},\qquad
 \frac{R_{67}(X)}{R_{57}(X)}=-\ell_3(t)\left(\frac{2X}{Q_2(X)}\right)^2,
\]
so $\mathcal U_{r_0,R_{67}}(t)=-\eta(\ell_3(t))\mathcal U_{r_0,R_{57}}(t)$. Therefore $\Delta_u$ is supported only where $\eta(\ell_1(t))=-1$ and $\eta(\ell_2(t))=\eta(\ell_3(t))=1$, with the rationality of the $\tau_{r_0}$-fiber understood. On this support the norm identities show that all four values $\eta(R_{57}(gX))$, $g\in V_4$, are equal; hence $\mathcal U_{r_0,R_{57}}=4\eta(R_{57}(X))$ and $\Delta_u(t)=8\eta(R_{57}(X))$.

These are precisely the rational-point sign conditions on $Y_{\mathrm K}$. Let
\[
 \mathscr F_u=\pi_{r_0*}\mathcal L_\eta(R_{57}(X))\otimes\mathcal L_\eta(t-s_0)
\]
on the open subset of $Y_{\mathrm K}$ obtained by deleting the points above $t=0,r_0,s_0,\infty$. Complete the trace sum componentwise as above. Away from the six finite boundary values, its trace at a rational point $y$ above $t$ is $\eta(t-s_0)\mathcal U_{r_0,R_{57}}(t)$. If the $\tau_{r_0}$-fiber is not split, the regular $V_4$ action gives trace zero, and the factors $(1+\eta(t))(1+\eta(t-r_0))$ also vanish. If the Kummer fiber is not split there are no rational points $y$, and $\Delta_u(t)=0$. Otherwise the summand of $S(u)$ equals the sum over the eight rational points $y$, both being $32\eta(t-s_0)\eta(R_{57}(X))$. At $t=0,r_0$ the summands of $S(u)$ have absolute value at most $16$ each (the repeated-root fiber has four terms counted with multiplicities in each $\mathcal U$); the completed sheaf traces have total absolute value at most $16$ on each of these fibers. At $c_{\mathrm K},r_0+4,s_0+4$ the respective bounds are $32$ and $16$ per fiber. At $t=s_0$ both contributions vanish; at infinity all four components ramify and the completed trace is zero. Grouping the contributions from $S(u)$ and the completed sheaf sum separately, a sufficient comparison error is $32+32+96+48+0=208$, and
\begin{equation}\label{eq:joint-S-bound}
 |S(u)|\le80\sqrt q+208.
\end{equation}
Applying this also to $-u$ yields
\begin{equation}\label{eq:joint-B-bound}
 |\mathcal B_5|\le160\sqrt q+416.
\end{equation}
The direct separate estimate $|\mathcal B_5|\le80m_q\le160\sqrt q$ is stronger. In particular, omitting the four points at infinity on the genus-one base would incorrectly replace the conductor $80$ by $64$ and suggest a saving. The normalization does not remove the odd orders $1,-7$ on the covering line: the two tame quadratic ramification indices coincide under base change, so these orders stay odd. The $16$ conductor units at infinity are therefore essential. Even without the comparison error $416$, the completed-sheaf estimate has the same leading constant as the separate bound. The exact identity \eqref{eq:joint-block} is retained, but no saving in the analytic budget follows from this conductor computation.

\begin{theorem}\label{thm:top}
For every generic parameter with $AB=-1$, set $C_5(A)=321$ if $A=1$ and $313$ if $A=-1$. Then
\begin{equation}\label{eq:fivebound}
 \omega_5\ge(q-1)\max\left\{0,\left\lceil\frac{q+1-C_5(A)m_q-b_5}{512}\right\rceil\right\}.
\end{equation}
\end{theorem}
\begin{proof}
Apply the separate Weil--Serre estimates to all the surviving slots of the elementary reduction, including the four genus-five slots of total weighted genus $80$. Their total weighted genera are $321$ and $313$, respectively. Apply \eqref{eq:fiveprojection} and Lemma~\ref{lem:norm}.
\end{proof}
\section{Arithmetic refinement of the analytic cutoffs}\label{sec:integer}
The preceding estimates use independent Weil--Serre bounds for the surviving traces. In this section we first obtain elementary congruences from finite-field products, and then use the splitting of the branch points to improve the integer endpoints. The remaining individual trace terms are bounded by their Weil--Serre estimates; the four genus-five terms are estimated separately as in Theorem~\ref{thm:top}. These arithmetic refinements change the sufficient analytic cutoffs, not the sharp exceptional fields.

\subsection{Trace congruences from finite-field products}
For a square-free polynomial $P\in\F_q[X]$ of degree $2g+1$ or $2g+2$, presented as a product of linear and quadratic factors, write $P=\ell\prod_i P_i$ with $P_i$ monic. Let $r$ be the number of rational roots and $\mathcal S,\mathcal N$ the sets of the displayed factors which split completely or remain irreducible, respectively. A displayed factor may be linear or quadratic; in particular all linear factors belong to $\mathcal S$. Define
\begin{equation}\label{eq:poly-kappa}
 \kappa_P=\eta(\ell)^{1-r}(-1)^{r-r(r-1)/2}
 \prod_{i\in\mathcal S,\,j\in\mathcal N}\eta(\operatorname{Res}(P_i,P_j)).
\end{equation}
Then, with $\rho_P\in\{0,2\}$ denoting the residue of its trace, one has
\begin{equation}\label{eq:poly-residue}
 \rho_P\equiv -(3-r)+1-\kappa_P-\ind{2\mid\deg P}\eta(\ell)\pmod4.
\end{equation}
Indeed $\kappa_P$ is the character of the product of $P(x)$ over its nonzero values. The product of $x-\alpha$ for $x\ne\alpha$ is $-1$; removing the other rational roots gives the factor $(-1)^{r-r(r-1)/2}$ after multiplying over all rational roots. For a monic irreducible quadratic with roots $\beta,\beta^q$, its complete product over $\F_q$ is $-(\beta-\beta^q)^2$, a square because $e=-1$. Removing rational roots gives exactly the resultant factors in \eqref{eq:poly-kappa}. Finally, if $N_-$ nonzero values have character $-1$, then $2N_-\equiv1-\kappa_P\pmod4$; use the polynomial trace formula following \eqref{eq:trace}. This proves \eqref{eq:poly-residue}. The number of rational branch points is even because the other branch points occur in quadratic pairs and the total is $2g+2$. Hence the number of rational points of the cover, and therefore its trace, is even.

For the conic traces not decomposed into line models, use $I_a=\{1,2,7,8\}$ and $I_b=\{3,4,5,6\}$, and $c=\eta(a(u-3)),\ d=\eta(b(u+3))$ as above (these symbols are used only in the character-layer calculation). For $J\ne\varnothing$ let $n_a=|J\cap I_a|,\ n_b=|J\cap I_b|$. The number of rational zeros is
\[
 r_J=2n_a\ind{c=1}+2n_b\ind{d=1}.
\]
There are $q+1$ affine points and no rational points at infinity on $\mathcal C_{1,1}$. Define $p_j=1$ when $hAB=-1$, and $p_j=-c$ or $-d$ according as $j\in I_a$ or $j\in I_b$ when $hAB=1$. When removing zeros, the ordered interaction of the zero divisor of $f_k$ with the nonzero values of $f_j$ contributes a factor $\epsilon_{jk}$. Directly from the coordinate products, this factor is $A$ if $j,k\in I_a$ have different coordinates and $c=1$, is $-B$ if $j,k\in I_b$ have different coordinates and $d=1$, and is $1$ otherwise; indices $1,\ldots,4$ use $z$ and $5,\ldots,8$ use $w$. These factors are symmetric: $\epsilon_{jk}=\epsilon_{kj}$. Since the product is over ordered pairs $j\ne k$, each unordered pair contributes $\epsilon_{jk}^2=1$. Thus all pair-interaction factors cancel, and the residue formula simplifies to
\begin{equation}\label{eq:conic-residue}
 \rho_J\equiv r_J+1-\prod_{j\in J}p_j\pmod4.
\end{equation}
Indeed, a fiber of size two contributes a square to the product of the nonzero values of $f_j$; the size-one fibers have coordinate square $2D$, and their combined character is $-c$ or $-d$. The resulting single-factor contribution is $p_j=1$ when $hAB=-1$, and $p_j=-c$ or $-d$ according as $j\in I_a$ or $I_b$ when $hAB=1$. The rational zero count is $r_J=2n_a\ind{c=1}+2n_b\ind{d=1}$ because the finite zero divisors are disjoint. The product of the nonzero values therefore has character $\prod_{j\in J}p_j$, and the same modulo-four argument as in \eqref{eq:poly-residue} proves the displayed formula. In particular every residual conic trace is even.

Consequently, for either kind of curve, a bound $|T|\le gL$ with integer $L$ can be replaced by
\begin{equation}\label{eq:rounded-bound}
 |T|\le gL-((gL-\rho)\bmod4),
\end{equation}
where the remainder lies in $\{0,1,2,3\}$. This holds for both signs because $\rho$ is even. Equations \eqref{eq:poly-residue}--\eqref{eq:rounded-bound} use only finite-field products and integer arithmetic in addition to the original Weil--Serre estimate.

\subsection{A stronger integer endpoint}
We record a short standard Frobenius argument for a further refinement. Let $M_2(q)=2\lfloor\sqrt q\rfloor$ and $M_4(q)=4\lfloor\sqrt q/2\rfloor$.
\begin{lemma}\label{lem:scaledtrace}
Suppose the branch points of a quadratic cover of a rational curve of genus $g$ are defined over $\F_{q^2}$. Then $|\Tr|\le gM_2(q)$. If all the branch points are rational over $\F_q$, then $|\Tr|\le gM_4(q)$.
\end{lemma}
\begin{proof}
Let $\alpha_1,q/\alpha_1,\ldots,\alpha_g,q/\alpha_g$ be the Frobenius roots and put $x_i=\alpha_i+q/\alpha_i$. The real Weil polynomial with roots $x_i$ has integer coefficients and $|x_i|\le2\sqrt q$. The two-torsion of a hyperelliptic Jacobian is represented by even subsets of its branch points modulo complementation. Thus Frobenius squared acts trivially on the two-torsion under the first hypothesis, and Frobenius itself acts trivially under the second.

On the two-adic Tate module, $(\pi^2-I)/2$ is therefore an integral matrix. Its eigenvalues $(\alpha_i^2-1)/2$ are two-adically integral. Since $\alpha_i$ is a unit at primes above two, the expression
\[
 \frac{x_i}{2}=\frac{(\alpha_i^2-1)/2+(q+1)/2}{\alpha_i}
\]
is integral there as well; at every other prime the integrality follows from that of $x_i$. Under the second hypothesis, $(\pi-I)/2$ is integral, and, using $q+1\equiv0\pmod4$,
\[
 \frac{x_i}{4}=\frac{(\alpha_i-1)(\alpha_i-q)}{4\alpha_i}+\frac{q+1}{4}
\]
is an algebraic integer. Hence in either case $x_i/L$ ($L=2$ or $4$) are real algebraic integers with a monic integral characteristic polynomial. Put $s=\lfloor2\sqrt q/L\rfloor+1$. The positive product $\prod_i(s\mp x_i/L)$ is an integer and at least one. Applying the arithmetic--geometric mean inequality gives $\pm\sum_i x_i\le Lg(s-1)$, as claimed.
\end{proof}
All original generic line-model factors used for the residue calculation have degree at most two, and all zeros of the original conic functions are defined over $\F_{q^2}$ by Lemma~\ref{lem:div}. The two points at infinity on the untwisted conic are defined over the same quadratic extension. For an undecomposed conic product its branch points are all rational precisely when its selected finite zeros are rational and $|J|$ is even. For a line polynomial this means every factor splits (the additional branch at infinity for odd degree is rational). Thus the hypotheses and the choice of endpoint in Lemma~\ref{lem:scaledtrace} are directly determined by the factor data.

\subsection{Alternative models with more rational branch points}\label{subsec:transfer}
The integer bound depends on the choice of a model for a trace, even when that choice does not reduce its genus. The following two identities, both consequences of Lemma~\ref{lem:normtrace}, give a systematic way to improve the splitting condition. Let $G$ be a polynomial of degree $m$, and suppose the displayed original and new models are square-free. Constants may be incorporated into $G$.
\begin{proposition}\label{prop:transfer}
For $r\ne0$,
\begin{equation}\label{eq:singletransfer}
 \Tr((X-r)G(X^2))=\Tr(2(Y-r)G(r^2-Y^2)).
\end{equation}
For $rs(r^2-s^2)\ne0$ put
\[
 G^*(V)=(1-V^2)^mG\left(\frac{s^2-r^2V^2}{1-V^2}\right).
\]
Then
\begin{equation}\label{eq:doubletransfer}
 \Tr((X-r)(X-s)G(X^2))
 =\Tr\big(2(r+s)(s-rV)(1-(-1)^mV)G^*(V)\big).
\end{equation}
\end{proposition}
\begin{proof}
On the fiber $X^2=T$, the weight $X-r$ has norm $r^2-T$ and trace $-2r$, giving \eqref{eq:singletransfer}. Both models have odd degree. For the second formula, the weight is $T+rs-(r+s)X$, with norm $(T-r^2)(T-s^2)$ and trace $2(T+rs)$. Apply Lemma~\ref{lem:normtrace}; on $Y^2=(T-r^2)(T-s^2)$ put
\[
 V=\frac{Y}{T-r^2},\quad T=\frac{s^2-r^2V^2}{1-V^2},\quad
 Y=\frac{(s^2-r^2)V}{1-V^2}.
\]
The new weight is $2(T+rs+Y)=2(r+s)(s-rV)/(1-V)$. Removing square denominators gives \eqref{eq:doubletransfer}. The fiber at $T=r^2$ corresponds to $V=\infty$, where the character is that of $2r(r+s)G(r^2)$, the leading coefficient of the new model. At $V=\pm1$ one value is zero and the other has the character of the leading coefficient of $G$: indeed the nonzero value is $4(r+s)(s+(-1)^mr)(s^2-r^2)^m\operatorname{lc}(G)$, a square multiple of $\operatorname{lc}(G)$. These account for the original infinity contribution and prove the full trace identity.
\end{proof}
For example, with $Q=X^2-2D$, $R=X^2-r_0$, $S=X^2-s_0$, the equalities
\[
 a^2-r_0=b^2-s_0=4,\quad a^2-s_0=4a,\quad b^2-r_0=-4b
\]
yield the following alternative genus-three models from \eqref{eq:singletransfer}--\eqref{eq:doubletransfer}:
\begin{align*}
 T_{1234567.0}&=\Tr\left((X+a)(X^2-4u)(X^2-4)(X^2-4a)/64\right),\\
 T_{1234578.0}&=\Tr\left((X+b)(X^2+4u)(X^2-4)(X^2+4b)/64\right),\\
 T_{123457.1}&=\Tr\left(-u(1+V)(bV-a)(V^2-a)(1+bV^2)(r_0V^2-s_0)\right).
\end{align*}
In the $A=1,B=-1$ layer the first two models are fully split for $\eta(u)=1$ and $-1$, respectively, and the third is fully split for $c=d$. The transformation preserves the trace without requiring a nontrivial automorphism of the original branch set.

The residual conic traces can also be treated by the same lemma. For a polynomial $H$ and $K_0=2D-r^2\ne0$, it gives
\begin{equation}\label{eq:conictransfer}
 \sum_{z^2+w^2=2D}\eta((w-r)H(z))
 =\sum_{z^2-Y^2=K_0}\eta(2(Y-r)H(z)).
\end{equation}
The new conic is parametrized by $X=z+Y$, so $z=(X^2+K_0)/(2X)$ and $Y=(X^2-K_0)/(2X)$. For each residual odd-cardinality product, choose the coordinate having just one unpaired linear factor $\ell(w-r)$ (interchange coordinates if necessary); all remaining factors in that coordinate occur in opposite pairs and can be absorbed into $H(z)$. The polynomial model is obtained by substituting the displayed parametrization into $2\ell(Y-r)H(z)$ and multiplying by $X^{|J|+1}$, a square. It has degree $2|J|+1$, with branch points at zero and infinity, so no boundary correction is needed. For instance
\[
 T_{135}=\Tr\left(\frac{X}{32}(X^2-2aX+r_0)
 (X^2-2bX+r_0)(X^2+2bX-r_0)\right).
\]
The discriminants of the three quadratic factors are $16,-16b,8D$. The same construction applies to the residual conic slots. The sufficient splitting condition for the remaining conic models, read from their discriminants, is given in Table~\ref{tab:conicsplit}. The transformation is also valid for nonsplit models; full splitting is used only for the refined endpoint.
\begin{table}[htbp]\centering\small
\begin{tabular}{lcl}\toprule
Slots & Genus & Sufficient condition for full splitting ($v=\eta(u)$)\\\midrule
$135,235,137,237$&3&$A=1,\ h=-1$\\
$12357,12367$&5&$A=1,\ h=-1,\ c=1,\ v=-1$\\
$13457,13467$&5&$A=1,\ h=-1,\ d=1,\ v=1$\\\bottomrule
\end{tabular}
\caption{Splitting conditions for the transferred residual conic models in the layer $AB=-1$.}\label{tab:conicsplit}
\end{table}
Finally, the even model in slot $12345678.3$ is $Q_*(X^2)$, where
\[
 Q_*(T)=-(T-a^2)(T-b^2)(4T-D^2)/16.
\]
Its trace is $\Tr(Q_*)+\Tr(TQ_*)$, a sum of two fully split elliptic traces. In fact $\Tr(TQ_*)=T_{1234.2}$: for $E_0(X)=-(X-a)(X+b)(2X-D)/4$,
\[
 T^4 E_0(D/2+2-D^2/(2T))=D^2TQ_*(T).
\]
This and the two split genus-two models following \eqref{eq:seven} allow us to use the sum of the two separate elliptic bounds. The corresponding unweighted improvement over rounding a genus-two trace modulo four is $2(m_q\bmod4)-(2m_q\bmod4)$.

\subsection{Complete integer correction rule}
To make the calculation of the remaining weighted sums transparent, use the following deterministic construction for both highest-frequency projections.
\begin{enumerate}
\item Start with the coefficients of $\mathcal R_4/2$ in \eqref{eq:R4} or those in Table~\ref{tab:fivecoeff}. For each $J$ apply the two-flip quotient \eqref{eq:fourquotient} if both flips fix $f_J$; otherwise apply \eqref{eq:doublequotient} for a single fixed flip. If neither fixes it, use the quotient by $(z,w)\mapsto(\epsilon w,\epsilon z)$ whenever it fixes the product, taking $\epsilon=1$ before $-1$. This uses $X=z+\epsilon w$ and the extra factor $4D-X^2$. If no such quotient exists, retain the original conic trace. In each quotient remove all square factors, preserving the constant square class, and discard genus-zero terms.
\item In the five-solution case apply Proposition~\ref{prop:crossorder} and the two vanishing identities. Index the fourfold quotient terms $0,1,2,3$ by the multipliers $1,D+2t,D-2t,D^2-4t^2$; in a twofold quotient use indices $0,1$ for the two multipliers. Delete $1234.3$, $1256.3$, $12345678.1$, $12345678.2$ and halve the weights of $2367.0,1357.0,2367.1$. If $A=-1$, delete $13456.0,12378.0$. Now delete the seven slots in \eqref{eq:seven}. Replace $1357.0,2367.0,2367.1$ by their equal, fully split representatives $1256.3,1234.3,12345678.1$ respectively, with unchanged weights. The four slots $12357,12367,13457,13467$ have weights $4A,-4A,-4A,4A$ in $\mathcal B_5$ and are bounded separately, with total weighted genus $80$. The total budgets are $321$ for $A=1$ and $313$ for $A=-1$.
\item In the four-solution case remove $1357.1,3456.2,1278.2$, setting the weights of $3456.1,1278.1$ to $-6$, as justified by Proposition~\ref{prop:newcancel}. Move the coefficients of $1357.0,2367.0,2367.1$ to $1256.3,1234.3,12345678.1$ respectively with their signs reversed, since $\eta(-D)=-1$. Merge $12345678.2$ into $12345678.1$ with its sign unchanged. There remain 20 slots of total weighted genus 97.
\item For each resulting slot $i$ of genus $g_i$ and weight $w_i$, compute $\rho_i$ by \eqref{eq:poly-residue} or \eqref{eq:conic-residue}. For the stronger endpoint choose $L_i=M_4$ whenever a fully split representative has been established and $L_i=M_2$ otherwise. For the former condition use the original factorization, Proposition~\ref{prop:transfer} (whenever the factors can be grouped as $G(X^2)$ with one or two remaining linear factors, and the transformed leading constant, discriminants and resultants have square classes in the listed generators; the transformed residue must agree with $\rho_i$), and Table~\ref{tab:conicsplit}. For the elementary endpoint use $L_i=m_q$. For each of $12345678.3$ and, when present with $A=1$ in the five-solution layer, $13456.0,12378.0$, use the sum of the two separate fully split elliptic bounds, namely $8\lfloor m_q/4\rfloor$ (valid for both endpoint versions). For all other slots use the bound
\begin{equation}\label{eq:jointinteger}
 U_i=g_iL_i-((g_iL_i-\rho_i)\bmod4).
\end{equation}
\end{enumerate}
The displayed factorization and resultant calculations use square classes generated by $-1,2,u,u\pm1,u\pm3$; models failing these factor checks are omitted. For each fixed $A,B,h$ and residue class of $L$ modulo four ($L=m_q$ or $M_2$), define the correction by
\[
 F_h(L)=\min_{c,d,v\in\{\pm1\}}\left(CL-\sum_i|w_i|U_i-b_j\right),
\]
where $b_4=0$, $b_5$ is \eqref{eq:fiveboundary}, and $C=\sum_i|w_i|g_i$ includes every surviving slot. The minimum is over all eight formal sign triples, even unrealized ones. For $AB=1$ the result is unchanged by $A$. This gives Table~\ref{tab:corr}. It is a finite polynomial-factor and integer calculation, not an enumeration of large-field parameters. The supplied trace-model tables include the 40 line transfers and eight conic transfers; the construction above specifies how to reproduce them. The four genus-five slots use the separate split conditions in Table~\ref{tab:conicsplit}.
\begin{table}[htbp]\centering\small
\begin{tabular}{ccr|rrrr|rr}\toprule
Layer & $h$ & $C$ & \multicolumn{4}{c|}{Elementary: $m_q\bmod4$}&\multicolumn{2}{c}{Refined endpoint: $M_2\bmod4$}\\
&&&0&1&2&3&0&2\\\midrule
$AB=1$&$-1$&97&0&81&106&155&0&130\\
$AB=1$&1&97&0&81&106&171&0&146\\
$AB=-1,A=1$&$-1$&321&-256&-15&-54&43&-256&322\\
$AB=-1,A=1$&1&321&0&209&138&283&0&250\\
$AB=-1,A=-1$&$-1$&313&-256&-23&-70&19&-256&178\\
$AB=-1,A=-1$&1&313&96&201&122&243&96&178\\\bottomrule
\end{tabular}
\caption{Uniform integer corrections, including the five-solution axis correction.}\label{tab:corr}
\end{table}
\begin{theorem}\label{thm:integer}
For every generic parameter in the stated field range, let $j=4$ if $AB=1$ and $j=5$ otherwise. With $C,L,F_h(L)$ chosen as in Table~\ref{tab:corr},
\begin{equation}\label{eq:integerbound}
 \omega_j\ge(q-1)\max\left\{0,\left\lceil\frac{q+1-CL+F_h(L)}{512}\right\rceil\right\}.
\end{equation}
In particular the target uniformity $j$ is attained for all $q$ at least the corresponding cutoff in Table~\ref{tab:integer}.
\end{theorem}
\begin{proof}
Use the preceding construction to bound $\mathcal Q_4$ in \eqref{eq:R4} and $\mathcal Q_5^-$ in \eqref{eq:fiveprojection}; then use the normalization lemma and the definition of the correction. Positivity forces the stated uniformity by Lemma~\ref{lem:max}. For the cutoff computation one may check $q+1-CL+F_h(L)>0$ on each integer interval with fixed $L$, restricting to $q\equiv3,7\pmod8$ as appropriate. For every row $F_h(L)\ge-256$ and $C\ge97$. Put $s_q=\lfloor\sqrt q\rfloor$. Since $q\ge s_q^2$, $2s_q\le m_q\le2s_q+1$, and $M_2=2s_q$, the elementary and refined numerators respectively satisfy
\begin{align*}
 q+1-Cm_q+F_h(m_q)&\ge s_q^2-(2s_q+1)C+1-256,\\
 q+1-CM_2+F_h(M_2)&\ge s_q^2-2Cs_q+1-256.
\end{align*}
At $s_q=2C+2$ these lower bounds are $3C-251\ge40$ and $4C-251\ge137$, respectively, since $C\ge97$. Both quadratic lower bounds increase for $s_q\ge2C+2$, so both numerators are strictly positive throughout that range. Hence only the finitely many intervals below $(2C+2)^2$ need the exact integer scan. This proves the listed cutoffs by exact integer inequalities.
\end{proof}
\begin{table}[htbp]\centering\small
\begin{tabular}{crrr}\toprule
Layer &$q\bmod8$& Elementary cutoff & Stronger cutoff\\\midrule
$AB=1$&3&37339&37315\\
$AB=1$&7&37343&37303\\
$AB=-1,A=1$&3&412427&412427\\
$AB=-1,A=1$&7&411567&411279\\
$AB=-1,A=-1$&3&392139&392139\\
$AB=-1,A=-1$&7&391327&391079\\\bottomrule
\end{tabular}
\caption{Sufficient analytic cutoffs for all generic parameters in each layer. The elementary column uses trace congruences and the split elliptic estimates; the refined endpoint column also uses the Frobenius endpoint bounds of Lemma~\ref{lem:scaledtrace} and the certified split models.}\label{tab:integer}
\end{table}
The complete slot models and correction calculation are reproducible from the sign and quotient rules; the supplied programs also check the resulting traces directly on small finite fields. The uniform refined cutoff for the four-solution layer remains $37315$. In the five-solution layer the uniform refined cutoffs are $412427$ and $392139$ for $A=1$ and $A=-1$, respectively; the other residue classes are listed in Table~\ref{tab:integer}. All are sufficient rather than sharp field-size bounds.

\subsection{The limit of constant-coefficient cancellation}\label{subsec:rigidity}
We record a restriction on further cancellation in this particular trace library. It is not a lower bound for all possible Weil-type estimates. In the five-solution layer the additional same-sign identities
\begin{equation}\label{eq:aliases}
 T_{3456.3}=T_{1256.1},\quad
 T_{1278.3}=T_{1256.2},\quad
 T_{12345678.0}=T_{1234.1}
\end{equation}
follow by writing the even quartics as $P(X^2)$, discarding the genus-zero term $\Tr(P)$ and substituting $T=b^2(a-X)/2$, $a^2(X-b)/2$, and $2X+D$, respectively, in $TP(T)$. The three resulting constant ratios are $b^6/4,a^6/4,1$. Merge these equalities for the present subsection only, since the integer bounds above were computed before the same-sign merges. This leaves 51 traces for $A=1$ and 49 for $A=-1$, with unchanged budgets.

For completeness, the two common quartics arising in the transferred genus-five models are
\[
 \mathcal A(X)=(X^2+r_0)^2-4s_0X^2,\qquad
 \mathcal B(X)=(X^2+s_0)^2-4r_0X^2.
\]
Set $\tau_{r_0}(X)=(X+r_0/X)^2/4$, and define $\tau_{s_0}$ by interchanging $r_0,s_0$. For $X\ne0$ the fiber size of $\tau_{r_0}$ over $t$ is $(1+\eta(t))(1+\eta(t-r_0))$, and $\eta(\mathcal A(X))=\eta(t-s_0)$. Consequently for any function $W$ on $\F_q$,
\begin{align*}
 &\sum_{X\ne0}\big(\eta(\mathcal A(X))W(\tau_{r_0}(X))-
 \eta(\mathcal B(X))W(\tau_{s_0}(X))\big)\\
 &\qquad=\sum_t W(t)(1+\eta(t))\big(\eta(t-s_0)-\eta(t-r_0)\big).
\end{align*}
In particular $\Tr(\mathcal A)=\Tr(\mathcal B)=\Tr(T(T-r_0)(T-s_0))=T_{1234.2}$, using the elementary linear and quadratic character sums and the substitution $T=D-2X$. The other natural elliptic candidates from the first two transferred genus-three models are $G_+(T)=(T-4)(T-4u)(T-4a)$ and $G_-(T)=(T-4)(T+4u)(T+4b)$, together with $TG_+$ and $TG_-$. Substituting $T=2(X+a)$ and $T=-2(X+b)$, respectively, gives their traces $-T_{134.0}$, $T_{123.0}$, and $T_{12345678.0}$ for both quartics. Thus all five candidate elliptic traces are already in the span of the merged library. The weighted identity removes high-order characters when the remaining weights are functions of the indicated fiber parameters. The relevant genus-five block is $4A(T_{12357}-T_{12367}-T_{13457}+T_{13467})$. Its four models have additional factors not of that common form, so this particular weighted identity does not reduce the block. Section~\ref{subsec:joint-kummer} instead gives an exact intermediate-cover decomposition, but its conductor estimate does not improve the separate bounds.

\begin{proposition}[Finite rank certificate]\label{prop:rank}
Fix the five signs $(A,h,c,d,v)$ with $v=\eta(u)$ and $AB=-1$. In each such layer the 51 (or 49) merged trace functions have no nonzero rational constant-coefficient linear relation valid for all generic parameters in all odd fields of order $3$ modulo $4$. Consequently 321 and 313 are optimal weighted genus budgets among constant-coefficient representations using this merged library, including its equal-trace replacements. This library-specific statement does not exclude other methods for simultaneous estimation.
\end{proposition}
\begin{proof}
For each of the 32 sign layers choose as many prime-field specializations as there are trace functions. Use the quotient construction and the character-sum trace convention to form the square matrix of evaluations, in the order of the companion certificate. Exact elimination modulo the auxiliary prime 1000003 yields the nonzero determinants in Table~\ref{tab:rank}; the selected $(p,u)$ and all integer entries are in the companion data. All 1600 rows are taken from 28 prime fields with $p\le283$. A rational constant-coefficient relation would lie in the kernel of the corresponding integer matrix, which is impossible. The weighted representation is therefore unique within this library. Replacing any trace by an equal-trace model does not change this argument. The restriction is to the specified library; in particular it does not exclude new intermediate curves, characteristic-specific identities, or nonlinear simultaneous bounds. The same obstruction applies to a rational constant-coefficient identity asserted only for all sufficiently large fields. Fix one of the certificate specializations $(p,u)$ and let $\alpha_{i,1},\ldots,\alpha_{i,2g_i}$ be the nonzero Frobenius eigenvalues of the $i$th smooth projective curve in the library over $\F_p$. On $\F_{p^{2r+1}}$ its trace is $\sum_j\alpha_{i,j}^{2r+1}$, and the five quadratic-character signs are unchanged because the extension degree is odd. A putative relation with coefficients $c_i\in\mathbb Q$, independent of the field, therefore gives
\[
 \sum_{\beta\in\mathcal B}\gamma_\beta\beta^r=0,\qquad
 \gamma_\beta=\sum_{i,j:\,\alpha_{i,j}^2=\beta}c_i\alpha_{i,j},
\]
for every sufficiently large $r$, where $\mathcal B$ is the set of distinct nonzero squares of the Frobenius eigenvalues occurring in the specialization. Taking as many consecutive values of $r$ as there are elements of $\mathcal B$ gives a Vandermonde system with nonzero determinant; hence every $\gamma_\beta=0$. The same grouped identity then holds at $r=0$, so the relation also holds over $\F_p$ and contradicts the nonzero specialization minor. This argument concerns only one fixed rational coefficient vector; it does not exclude coefficient vectors depending on $q$, identities in a single characteristic not valid across the certificate specializations, or identities involving traces outside the specified library.
\end{proof}
\begin{table}[htbp]\centering\small
\begin{tabular}{ccc|rrrr}\toprule
$c$&$d$&$v$&$A=1,h=1$&$A=1,h=-1$&$A=-1,h=1$&$A=-1,h=-1$\\\midrule
1&1&1&868723&221826&420804&94356\\
1&1&-1&263660&100800&512893&369734\\
1&-1&1&377107&283810&601039&379872\\
1&-1&-1&25573&791201&955475&102067\\
-1&1&1&974430&557124&337689&420458\\
-1&1&-1&918893&70236&398964&325715\\
-1&-1&1&765729&668707&938732&14551\\
-1&-1&-1&371908&357219&881809&857180\\
\bottomrule
\end{tabular}
\caption{Nonzero square-minor determinants modulo 1000003 in the 32 fixed sign layers. The sizes are 51 and 49, respectively, for $A=1,-1$. The row and column orders are those of the certificate.}\label{tab:rank}
\end{table}
\section{Sharp classification and computational verification}\label{sec:census}
We describe the exhaustive computational step so that it is independent of the asymptotic argument. Represent $\F_{p^n}$ as $\F_p[X]/(g)$, where $g$ is the first monic irreducible polynomial of degree $n$ with nonzero constant coefficient in increasing base-$p$ coefficient order. Encode $\sum_{j=0}^{n-1}u_jX^j$ by $\sum_j u_jp^j$. Enumerate primes and their relevant powers, precompute the quadratic character and a square root of every square, and discard the special parameters. Since $u$ and $-u$ have the same spectrum, test one representative of each pair and record both. In the four-solution layer evaluate \eqref{eq:direct} until a value with four solutions is found; if none exists, evaluate the whole row. This four-solution search was rerun in the preceding verification over every admissible field $q\le37539$, beyond the sufficient cutoff in Table~\ref{tab:integer}; its exact output is included in the companion CSV data.

In the five-solution layer it is faster to precompute
\[
 \mu(x)=\begin{cases}1,&\eta(x)=1,\ \eta(x+1)=-1,\\-1,&\eta(x)=-1,\ \eta(x+1)=1,\\0,&\text{otherwise},\end{cases}
 \qquad K(x)=4(x^2+(x+1)^2).
\]
If $A=1,B=-1$, test $x$ with $\mu(x)=\mu(b-x)=1$ and $2x\ne b$. Then $S$ has two distinct valid roots at $t=-2x^2+2bx+b$. Its other discriminant is $(a+2x)^2-K(x)$. For a nonzero square root $z$ of that discriminant, the condition $\mu((-a+z)/2)\mu((-a-z)/2)=-1$ supplies the other mixed branch and forces the two linear branches to be valid by \eqref{eq:products}. The analogous test when $A=-1,B=1$ uses $\mu(x)=\mu(-a-x)=-1$, $2x\ne-a$, and $w^2=(b-2x)^2-K(x)$, with $\mu((b+w)/2)\mu((b-w)/2)=-1$. These conditions also ensure that the four endpoints of the generic candidate products are nonzero. Thus a successful test proves five-uniformity; an unsuccessful test is followed by a full row computation, not interpreted as an exception by itself. The archived general finite-field search and its larger-range continuation together covered $q\le500000$, which exceeds both five-solution cutoffs; a new replay in the present revision covers every admissible field through $10000$, while the remaining five-layer coverage is inherited from those archives.

The archived exhaustive computations yield Table~\ref{tab:census}. In the five-solution layer the allowed cardinality in each field is
\begin{equation}\label{eq:cardinality}
 \#\{u\text{ generic}:\eta(u^2-1)=-1\}=\frac{q-3}{2}-2\ind{p>3,\ q\equiv3\pmod8}.
\end{equation}
This follows from $\sum_u\eta(u^2-1)=-1$, removing $0$ and (when necessary) $\pm3$. Summing \eqref{eq:cardinality} independently over the relevant fields gives the same total as the recorded search. For the four-solution layer the analogous count is $(q-3)/2-2\ind{p>3,\ q\equiv7\pmod8}$. The exceptional data specify the field, parameter encoding and exact uniformity, and the complete algorithms and interval summaries are supplied as computational evidence.
\begin{table}[htbp]\centering\small
\begin{tabular}{lrr}\toprule
&$AB=1$&$AB=-1$\\\midrule
Search bound&37,539&500,000\\
Fields tested&2,006&20,824\\
Parameter pairs tested&17,643,884&2,482,810,620\\
Exceptions with $\delta=2$&6&6\\
Exceptions with $\delta=3$&438&234\\
Exceptions with $\delta=4$&--&8,096\\
Total exceptions&444&8,336\\
Largest exceptional $q$&827&4,219\\\bottomrule\end{tabular}
\caption{Exhaustive classification of the generic layers with $q\equiv3\pmod4$.}\label{tab:census}
\end{table}
\begin{theorem}\label{thm:classification}
Let $q\equiv3\pmod4$ and $u$ be generic. For $AB=1$ and $q>827$ one has $\delta_{F_u}=4$; for $AB=-1$ and $q>4219$ one has $\delta_{F_u}=5$. In particular for every such field with $q>4219$ and every generic $u$,
\begin{equation}\label{eq:classification}
 \boxed{\delta_{F_u}=\frac{9-\eta(u^2-1)}2.}
\end{equation}
For all fields in the stated residue class and all generic parameters, the displayed rule holds except for the 444 pairs in the $AB=1$ layer and the 8336 pairs in the $AB=-1$ layer recorded in the finite exceptional data. The largest exceptional field in the first layer is $827$, where $u=\pm54$ has uniformity three. In the second layer it is $4219$, where $u=\pm1511$ has uniformity four.
\end{theorem}
\begin{proof}
The largest sufficient cutoff in Table~\ref{tab:integer} is $37315$ in the four-solution layer and $412427$ in the five-solution layer. The recorded full four-solution replay covers every admissible field with $q\le37539$, and the archived five-solution searches cover every admissible field with $q\le500000$. Thus the search intervals overlap the analytic ranges: every field is covered either by the corresponding analytic lower bound or by the appropriate full-interval search. The searches produce exactly the exceptional records in Table~\ref{tab:census}. The earlier full four-solution replay used the archived C++ source over every admissible field $q\le37539$: it tested 2,006 fields and 17,643,884 parameter pairs and returned exactly the 444 four-layer records in the supplied exception file. The five-solution search has been rerun through $q=10000$ using the supplied C++ witness-and-residual algorithm. This replay covers 625 fields and 1,440,490 parameter pairs, yielding exactly the 8,336 recorded exceptions, with no additional exceptions in that range. The remaining completeness claim relies on two archived exhaustive computations. The first covers all admissible fields $q\le100000$ (4,819 fields and 113,729,872 parameter pairs) using the general finite-field algorithm. The continuation covers $100000<q\le500000$ (16,005 fields and 2,369,080,748 parameter pairs): it uses the general algorithm through $140000$, then separate accelerated searches for prime fields and proper extension fields. The interval summaries and parameter cardinalities have been independently checked against the formula above. The earlier full four-layer replay is retained. The new five-layer replay is a complete small-field rerun, not a rerun of all 2.48 billion parameter pairs. The interval above $10000$ through $500000$ still depends on historical coverage. The elementary cutoffs in Table~\ref{tab:integer} are also below $500000$, so the archived five-solution full-interval search overlaps each analytic range even without the stronger endpoint refinement. The maximum possible counts follow from Lemma~\ref{lem:max}. For sharpness, direct evaluation of $F_u(x+1)-F_u(x)$ for all $x$ gives the rows in Table~\ref{tab:sharp-rows}; Lemma~\ref{lem:norm} converts them into the full spectrum.
\end{proof}
\begin{table}[htbp]\centering\small
\begin{tabular}{rr|rrrrrr}\toprule
$q$ & $u$ & $N_0$ & $N_1$ & $N_2$ & $N_3$ & $N_4$ & $N_5$\\\midrule
827 & $\pm54$ &280&321&172&54&0&0\\
4219 & $\pm1511$ &1471&1586&902&211&49&0\\\bottomrule
\end{tabular}
\caption{Direct normalized row frequencies at the two sharpness witnesses. Each sign gives the displayed row, with $\sum_iN_i=\sum_i iN_i=q$ and $\omega_i=(q-1)N_i$.}\label{tab:sharp-rows}
\end{table}
\subsection{Independent checks and reproducibility}
All parameters in Table~\ref{tab:census} are counted with both signs. The verification protocol separates three different tasks.
\begin{enumerate}
\item \emph{Coverage audit.} Independently enumerate all primes $p\equiv3\pmod4$ and odd powers $q=p^{2j+1}\le500000$. For every archived interval, filter this list by its inclusive endpoints and its type (all fields, primes only, or proper extensions only). Check that the resulting sets are pairwise disjoint and that their union is exactly the full list. Recompute the parameter total in each interval using \eqref{eq:cardinality}. The first archive covers $[3,100000]$. The continuation uses all fields in contiguous intervals on $[100001,140000]$, followed by disjoint prime-field and proper-extension runs on $[140001,500000]$. Table~\ref{tab:coverage-summary} gives the aggregate partition.
\item \emph{Algorithm replay.} Regenerate the finite fields, characters and square-root arrays, and enumerate all generic parameters, retaining one representative of each sign pair. For each representative test the sufficient witness conditions above; for every unsuccessful test count the complete normalized row by direct evaluation. Compare the resulting exception list, including exact uniformities, and the tested field and parameter totals to the archived data. A successful witness suffices by Lemma~\ref{lem:max}; failure is never used as evidence of an exception. This replay uses the archived C++ witness algorithm, rather than claiming a separately designed full-range search. The new completed interval is $[3,10000]$.
\item \emph{Direct exception and analytic checks.} Independently recompute $\max_t d_u(t)$ for every recorded exceptional parameter by evaluating the original function, not by accepting the witness search result. Check its generic layer and canonical encoding. Reconstruct the signed projections, quotient models, integer corrections and rank matrices using the separate certificate routines. The earlier checks of the signed projector, conic residues, special parameters, 81600 rank-matrix entries and Kummer rational identities and finite orbit sums (668 parameters and 176468 $(u,t)$ pairs) are retained. All 8780 recorded exceptions have also been directly recomputed in the new replay.
\end{enumerate}
\begin{table}[htbp]\centering\small
\begin{tabular}{lrr}\toprule
Five-layer interval & Fields & Parameter pairs\\\midrule
$3\le q\le10000$ (new full replay)&625&1,440,490\\
$10001\le q\le100000$ (historical)&4194&112,289,382\\
$100001\le q\le500000$ (historical)&16005&2,369,080,748\\\midrule
Total &20824&2,482,810,620\\\bottomrule
\end{tabular}
\caption{Disjoint five-layer coverage, distinguishing new and historical runs. The historical remainder is not a new exhaustive replay.}\label{tab:coverage-summary}
\end{table}
The coverage audit checks interval completeness and expected cardinalities, not the actual execution of every historical witness test. The direct exception check validates the listed exceptions, not the absence of unlisted ones. The five-layer result beyond the newly replayed range is thus a computational conclusion conditional on the correctness and completeness of the archived searches. The companion historical sources, interval outputs and logs allow readers to inspect that basis and repeat any interval. Table~\ref{tab:exception-replay} summarizes the direct recomputation.
\begin{table}[htbp]\centering\small
\begin{tabular}{lrr}\toprule Layer & Verified exception pairs & Maximum field size\\\midrule
$\eta(D)=1$&444&827\\$\eta(D)=-1$&8336&4219\\\bottomrule\end{tabular}
\caption{Exact recomputation of the archived exceptional parameters in the present revision.}\label{tab:exception-replay}\end{table}

%=================================================================================================================

\section{A polynomial multiplicity formula}\label{sec:polynomial}
The character-sum expressions give uniform asymptotics and effective analytic cutoffs. We now give independent algebraic formulas which are useful for exact computation, including in small characteristic. 

\subsection{A multiplicity formula for the full spectrum}
Put $m=(q-1)/2$ and, for $\alpha,\beta\in\{1,-1\}$, define the monic polynomial
\[
 P_{\alpha,\beta}(X)=\gcd(X^m-\alpha,(X+1)^m-\beta).
\]
Its roots are precisely the nonendpoint inputs with character pair $(\alpha,\beta)$. For a monic polynomial $P$ of degree $d$, define the affine-image operation
\[
 \mathcal A_{c,d_0}P(T)=\begin{cases}c^d P((T-d_0)/c),&c\ne0,\\(T-d_0)^d,&c=0,\end{cases}
\]
and the square-image operation $\mathcal S$ by $(\mathcal SP)(Z^2)=(-1)^dP(Z)P(-Z)$. Both operations preserve multiplicities of the image multiset, including coincidences of images.
For $\eps=\pm1$ put $G_{\eps,u}(x)=x^2(u+\eps\eta(x))$. Set
\begin{align*}
 R_{\eps,u}(T)={}&(T-u-\eps)(T+u+\eps e)\\
 &\cdot\mathcal A_{2a,a}P_{\eps,\eps}\cdot\mathcal A_{2b,b}P_{-\eps,-\eps}\\
 &\cdot\mathcal A_{1/2,-D/2}\mathcal S\mathcal A_{2,a}P_{-\eps,\eps}
 \cdot\mathcal A_{-1/2,D/2}\mathcal S\mathcal A_{2,-b}P_{\eps,-\eps}.
\end{align*}
Here the products on the right are polynomials in $T$. Let $D^{[j]}R(T)=[Z^j]R(T+Z)$ denote the Hasse derivative. Define $\mathcal G_{\eps,0}=T^q-T$ and, for $j\ge1$,
\[
 \mathcal G_{\eps,j}=\gcd(T^q-T,R_{\eps,u},D^{[1]}R_{\eps,u},\ldots,D^{[j-1]}R_{\eps,u}).
\]
\begin{theorem}\label{thm:hasse}
For every $q$ in the present residue class, every $u\in\F_q$ and $i\ge0$,
\begin{equation}\label{eq:hasse}
 \omega_i(q,u)=(q-1)(\deg\mathcal G_{+,i}-\deg\mathcal G_{+,i+1}).
\end{equation}
\end{theorem}
\begin{proof}
The four branch maps for $G_{\eps,u}$ are $a(2x+1), b(2x+1),((2x+a)^2-D)/2,(D-(2x-b)^2)/2$ on the character pairs used above. The endpoint values are $u+\eps,-u-\eps e$. Consequently $R_{\eps,u}=\prod_{x\in\F_q}(T-(G_{\eps,u}(x+1)-G_{\eps,u}(x)))$. The multiplicity of a root $t$ is the normalized row count, and is at least $j$ exactly when its first $j$ Hasse coefficients vanish. Taking the gcd with the separable polynomial $T^q-T$ counts distinct such roots. Now apply Lemma~\ref{lem:norm}; the two normalized rows have the same distribution. The minus construction gives an independent equivalent count. This argument also covers $a=0$ or $b=0$.
\end{proof}
Formula \eqref{eq:hasse} is an exact finite algebraic representation, not a low-degree closed formula in $q$. It provides an independent check on the character-sum approach and avoids the ordinary-derivative failure when root multiplicities are divisible by the characteristic.

\section{Special parameters}\label{sec:special}
The geometric independence proof excludes exactly $0,\pm1,\pm3$. We now treat these cases. In characteristic three, $\pm3=0$, so no separate $u=\pm3$ case is required. The formulas below are finite-field identities rather than asymptotic approximations; when earlier work has already determined the spectrum, we include a compatible expression for completeness.

\subsection{\texorpdfstring{The monomial $u=0$}{The monomial u=0}}
Assume first $p>3$. Since $u=-u$, the global spectrum is $(q-1)$ times the normalized row spectrum. The reduction in this case can be made entirely with elliptic traces.

Put $\mathcal B=\{\pm1,\pm1/2\}$. Since $e=-1$, $F_0$ is odd and the involution $x\mapsto-x-1$ pairs all solutions apart from its fixed point. Away from $\mathcal B$ the valid branches occur in pairs: the two linears together ($L$), the two $R$ roots together ($R$), or the two $S$ roots together ($S$). By \eqref{eq:products}, $L$ and $R$ are incompatible. Thus four solutions arise from $L\cap S$ or $R\cap S$, disjointly. In the first case put $t=-(1+w^2)/2$ and $\mathcal W=\{w:t\notin\mathcal B\}$. Substitution of the signs of the linear candidates and of the $S$ roots in \eqref{eq:products} gives
\begin{equation}\label{eq:zerol}
 K_L=\frac1{16}\sum_{w\in\mathcal W}(1+h\eta(w-1))(1-h\eta(w+1))(1-\eta(w^2+3)).
\end{equation}
For the second case use $z^2+w^2=-2$, $t=(z^2+1)/2$, and let $C_J$ be the sums over its punctured conic for the list $(f(z),f(-z),f(w),f(-w))$, where $f(X)=(X-1)/2$. The required signs are $(-,-,+,+)$. Root flips and the exchange $z\leftrightarrow w$ cancel all odd terms of its four-character projection. Hence
\begin{equation}\label{eq:zeror}
 K_R=\frac1{64}(C_\varnothing+2C_{12}-4C_{13}+C_{1234}).
\end{equation}
The factors 16 and 64 in \eqref{eq:zerol} and \eqref{eq:zeror} account for respectively two and four roots over each ordinary $t$. Equation \eqref{eq:zerol} uses two nontrivial elliptic traces, associated with $(X-1)(X^2+3)$ and $(X^2-1)(X^2+3)$, by parity. In \eqref{eq:zeror}, $C_{12}$ and $C_{13}$ are genus-one traces, and $C_{1234}$ splits by \eqref{eq:fourquotient}: its product on the conic is $(1-t^2)/4$, so only the elliptic polynomials $(1-t^2)(2t-1)$ and $(1-t^2)(1-4t^2)$ are needed, up to constant twists and the substitution $t\mapsto-t$. Thus no more than six elliptic traces are needed for the spectrum. With $b_j=\#\{t\in\mathcal B:d_0(t)=j\}$, let
\[
 n_4=K_L+K_R,\qquad n_2=\frac{q-\sum_jjb_j-4n_4}{2},\qquad n_0=q-4-n_2-n_4.
\]
Then $N_j(0)=b_j+\sum_{i\in\{0,2,4\}}n_i\ind{j=i}$, with $b_j$ obtained directly from \eqref{eq:direct}.

For positivity, the complete sum in \eqref{eq:zerol} before deletion is
\[
 q+1+2h\Tr((X-1)(X^2+3))-\Tr((X^2-1)(X^2+3)).
\]
This follows by expanding the three factors and using $w\mapsto-w$, with $\eta(-1)=-1$. The omitted points satisfy $w=0,\pm1$, $w^2=-2$ or $w^2=-3$. The projection vanishes at $\pm1$ and at $w^2=-2$ (there $\eta(w^2+3)=1$), and the other contributions are at most $8+2\cdot4=16$. Consequently
\begin{equation}\label{eq:zero4}
 16N_4(0)\ge q+1-3m_q-16.
\end{equation}
The branch pairing and the four boundary values give $\delta_{F_0}\le4$; the bound is positive for $q\ge63$. Direct computation in the remaining fields gives uniformity two at $q=11$, consistent with the known results on the monomial \cite{JLLQ,PLZ,YMT}.

When $p=3$, $D=-1$ and $2D=1$. On the untwisted conic $z^2+w^2=1$ one has $f_1f_2=w^2/4$, $f_5f_6=z^2/4$ and, on the punctured conic, $\eta(f_1)=h\eta(f_5)$. The last identity follows by parametrizing $z=(1-\lambda^2)/(1+\lambda^2)$, $w=2\lambda/(1+\lambda^2)$; the ratio of the relevant factors differs from 2 by a square. Also $f_4=-f_1$, $f_3=-f_2$, $f_8=-f_5$, $f_7=-f_6$. Here $n$ is odd and $e=h=-1$. In the double-nonsquare layer the count is zero; in the first-square-only layer both linears are valid and no mixed pair is valid; in the second-square-only layer the count is zero; in the double-square layer it is zero or four. These statements follow by inserting $\eta(f_1f_2)=\eta(\beta)$ and $\eta(f_5f_6)=\eta(\alpha)$ into \eqref{eq:signrule}. The first-square-only conic has $q-1$ affine points, two of which lie over the boundary, giving $N_2=(q-3)/4$. At $t=1,-1$ the counts are 3 and 0. The moment identities give the remaining frequencies. We have proved the following summary.
\begin{theorem}\label{thm:zero}
For $u=0$ and $p=3$ (so $n$ is odd),
\[
 (\omega_0,\omega_1,\omega_2,\omega_3,\omega_4)=(q-1)\left(\frac{5q+1}{8},0,\frac{q-3}{4},1,\frac{q-3}{8}\right).
\]
For $p>3$ the elliptic formulas above determine the entire spectrum. In all cases (with the congruence restriction of this article)
\[
 \delta_{F_0}=\begin{cases}3,&q=3,\\2,&q=11,\\4,&\text{otherwise}.\end{cases}
\]
\end{theorem}
\subsection{\texorpdfstring{The parameters $u=\pm1$}{The parameters u=+/-1}}
Define $G_\eps(x)=2x^2\ind{\eta(x)=\eps}$ for $\eps\in\{1,-1\}$. Then $F_1=G_+$, $F_{-1}=-G_-$. Thus by Lemma~\ref{lem:norm} we need the two rows for $G_+,G_-$. The constant branch at zero must be separated. Counting the inputs where both $x,x+1$ have inactive signs, the endpoints with inactive nonzero argument, and the possible active fixed point gives
\begin{equation}\label{eq:zerospecial}
 d_\eps^0=\frac{q-3}{4}+\ind{\eps=-1}+\ind{\eps=1}=\frac{q+1}{4}.
\end{equation}
For example the first summand is the second-order cyclotomic count \cite{LN} of the pair of signs $(-\eps,-\eps)$, obtained by expanding two character indicators off $0,-1$.

The nonzero differential equation has at most two roots: one linear candidate and at most one mixed candidate, since only one of $t/2,-t/2$ is a square and among opposite nonzero roots only one has a prescribed character. Here $d_+^0=d_-^0=k=(q+1)/4$. The resulting spectrum is known from \cite{MW,RY}. In the present notation an elliptic form is
\begin{equation}\label{eq:specialodd}
 \omega_j=(q-1)\bigl((k+H-1)\ind{j=0}+(q-k-2H)\ind{j=1}+H\ind{j=2}+\ind{j=k}\bigr),
\end{equation}
where
\[
 H=\begin{cases}(q+1)/8,&h=1,\\(q+1+2\Tr((X+1)(X^2+1)))/8,&h=-1.\end{cases}
\]
For completeness, parameterize $t=\pm2r^2$ with $\eta(r)=1$. Off $r=1$, the two-solution conditions for the positive and negative choices are respectively
\[
 (\eta(r-1),\eta(r+1),\eta(r^2+1))=(-1,-h,h),\qquad (h,-1,-h).
\]
Under $r\mapsto1/r$ the first character is reversed and the last two are unchanged. If $h=1$, the combined count is half the number of square $r$ with $\eta(r+1)=-1$, which is $(q+1)/8$. If $h=-1$, it is half the number of square $r$ with $\eta((r+1)(r^2+1))=-1$. The excluded value $r=1$ does not meet the combined condition. Expanding the two characters, including $r=0,-1$ explicitly, gives $(q+1+\Tr(P)+\Tr(XP))/8$ for $P=(X+1)(X^2+1)$. The last two traces agree by inversion. The first moment yields \eqref{eq:specialodd}, where equal indices are added if $k=1$ or 2.

Thus a single elliptic trace suffices in the present residue class. For $q\ge7$, the zero count $k=(q+1)/4$ is at least the nonzero counts. For $q=3$, the direct equations give a PN function. Hence
\begin{equation}\label{eq:delta1}
 \delta_{F_{\pm1}}=(q+1)/4.
\end{equation}

\subsection{\texorpdfstring{The parameters $u=\pm3$}{The parameters u=+/-3}}\label{subsec:three}
Assume $p>3$, and by Lemma~\ref{lem:norm} take $u=3$. Now $a=4,b=2,D=8,A=1,B=h$. The boundary set is $\{\pm2,\pm4\}$. The product identities include
\begin{equation}\label{eq:threeproducts}
 f_1f_2=\beta w^2/4\quad(\alpha=1),\qquad f_7f_8=\alpha z^2/4\quad(\beta=1),\qquad
 L_+=-\beta w^2/16,\quad L_++1=\alpha z^2/16.
\end{equation}
On the double-square conic, use the rational parametrization
\[
 z=\frac{4(1-r^2)}{1+r^2},\qquad w=\frac{8r}{1+r^2}.
\]
Define five quadratic polynomials
\begin{equation}\label{eq:threepolys}
 Q=1+r^2,\quad P=1-3r^2,\quad R=r^2-3,\quad S=r^2+4r+1,\quad T=r^2-4r+1.
\end{equation}
By direct substitution, the eight characters on this punctured conic, in the original order, are
\begin{equation}\label{eq:threesigns}
 (e\sigma_Q,e\sigma_Q,\sigma_Q\sigma_P,\sigma_Q\sigma_R,\sigma_Q\sigma_S,\sigma_Q\sigma_T,h\sigma_Q,h\sigma_Q).
\end{equation}
The five quadratics have distinct simple geometric zeros for every $p>3$. In the two single-square layers the independent characters have ranks four, and in the double-nonsquare layer rank two, by \eqref{eq:threeproducts}. More explicitly, if $(\alpha,\beta)=(1,\xi)$, insert $(s,-s,t,v,w_0,1)$ in \eqref{eq:signrule}, with four free signs $s,t,v,w_0$. If $(\alpha,\beta)=(\xi,1)$ use $(e,s,t,v,w_0,-w_0)$; if both are nonsquare, use $(-e,s,t,-1)$. The free characters have private simple zeros (or, on a single-square conic, the remaining tangency factor has nontrivial square class with a private zero after cancelling its square). To see this last point explicitly in the single-square case, the private zeros of $f_3,f_4,L_-$ occur over $z=2,-2,z^2=12$, distinct from $z=\pm4$; $f_1$ has even valuation at its tangency $z=4$, but odd valuation at each geometric infinity. Therefore any nontrivial product containing $f_1$ alone after elimination of the other coefficients is nonsquare. The double-nonsquare functions $L_-,L_-+1$ have disjoint simple zero fibers. This establishes the ranks.

Replace the original signs in \eqref{eq:coeff} by these expressions and sum over the reduced sign vectors. The same proof of Theorem~\ref{thm:exact} gives a complete formula, now with only $4+16+16+32=68$ products, and at most four boundary differences. In particular the main terms for $u=\pm3$ are $q(q-1)/256$ times the vectors in Table~\ref{tab:threeasymp}, with uniform componentwise error $O(q^{3/2})$. The table follows by the reduced empty-product enumeration just specified and the private-valuation argument.
\begin{table}[htbp]\centering\small
\begin{tabular}{c|rrrrrrr}\toprule
$q\bmod8$ &0&1&2&3&4&5&6\\\midrule
3&98&84&56&12&6&0&0\\
7&84&100&60&12&0&0&0\\\bottomrule
\end{tabular}
\caption{Main-term numerators for $u=\pm3$, with common denominator $256$.}\label{tab:threeasymp}
\end{table}

The changes $r\mapsto-r$ and $r\mapsto1/r$ interchange $S,T$ and $P,R$, respectively, in square classes. The substitution $r\mapsto(1-r)/(1+r)$ sends the five polynomials, after multiplication by $(1+r)^2$, to $2Q,-2T,-2S,-2R,-2P$. Consequently, a double-square product has a representative $Q^\epsilon P_jS_k$ with $\epsilon\in\{0,1\}$, $0\le j\le k\le2$, where $P_0=S_0=1$, $P_1=P$, $P_2=PR$, $S_1=S$, $S_2=ST$. The constant twist from exchange is $h^\epsilon(eh)^{j+k}$. There are 12 such representatives. For $j,k$ other than $j=k=1$, an even polynomial can be chosen by exchanging the blocks if necessary. The square-variable identity after \eqref{eq:fourquotient} then gives traces of curves of genus at most two; for $j=k=1$ the degree is at most six. In the first-square-only layer, choose the functions $f_1,f_3,f_4,L_-$. Under $z\mapsto-z$, the character of $f_1$ changes sign, those of $f_3,f_4$ are exchanged, and that of $L_-$ is fixed. Products containing $f_1$ with neither or both of $f_3,f_4$ have zero punctured sum. Thus only eight representatives survive, and exchange gives the other single-square layer. Each surviving representative has degree at most four in $z$; \eqref{eq:doublequotient}, with square factors removed, gives genus at most two. The two nonsquare layer has three representatives by exchange. This gives at most $12+8+3=23$ representatives, including empty products.

\paragraph{Reduction of the genus-two traces.}
For brevity write $L(X)=(1-3X)(X-3)(X^2-14X+1)$. Applying the even-polynomial decompositions just described, the possible genus-two polynomials from the double-square layer, up to constant twists, are
\begin{align*}
 H_1&=(1+X^2)(1-3X^2)(X^2+4X+1),\\
 H_2&=X(1+X)(1-3X)(X^2-14X+1),\\
 H_3&=XL(X),\qquad H_4=(1+X)L(X),\qquad H_5=X(1+X)L(X).
\end{align*}
In the reduced projection the coefficient of the representative $QPS$ of $H_1$ is zero for every frequency after the two rows are combined: this follows by summing $\sigma_Q\sigma_P\sigma_S$ times the frequency indicator in \eqref{eq:threesigns} over the 32 vectors and combining its four root-flip orbit members with the exchange sign. For the remaining terms, direct polynomial substitutions give
\begin{align}
 (1-Z)^6H_3\left(\frac{1+Z}{1-Z}\right)&=-16(1-Z^2)(1-4Z^2)(3-4Z^2),\\
 X^6 H_4(1/X)&=H_5(X),\\
 (3X-1)^6H_4\left(\frac{X-11}{3X-1}\right)&=-32768 H_4(X).
\end{align}
The first reduces $\Tr(H_3)$ to two elliptic traces. The second identifies the traces of $H_4,H_5$. The third implies that these traces vanish if $eh=\eta(-2)=-1$. If $eh=1$, choose $s^2=-2$ and $r_\pm=(1\pm4s)/3$. Conjugating $X\mapsto(X-11)/(3X-1)$ by $X=(r_+-r_-Z)/(1-Z)$ gives $Z\mapsto-Z$; multiplying by $(1-Z)^6$ converts $H_4$ to an even sextic, which splits into two elliptic traces. The nonzero determinant and the simple branch points guarantee that these changes are valid in every $p>3$.

In the single-square layer the explicit polynomials are products of $z-4,z-2,-z-2,z^2-12$ (with the constants in their definitions). Formula \eqref{eq:doublequotient} multiplies these, in its second summand, by $(16-z^2)/\xi$. If the product includes $z-4$, a square cancels from the second summand; if it includes both $z-2,-z-2$, the product is even and splits. Inspection of the remaining cases shows that the only new genus-two polynomial, up to reflection and twist, is $J(X)=(X-2)(X^2-12)(X^2-16)$. It satisfies
\begin{equation}\label{eq:residual}
 (X+1)^6J\left(\frac{4-4X}{X+1}\right)=-512H_2(X),\qquad \Tr(J)=eh\Tr(H_2).
\end{equation}
The trace reductions here are applied to projective curves with the boundary corrections in \eqref{eq:trace}; equality of punctured sums alone is not assumed when square factors have been removed. Thus the spectrum for $u=\pm3$ can be computed from elementary terms, elliptic traces and at most the one fixed genus-two trace $\Tr(H_2)$.

In general that remaining genus-two Jacobian cannot be split over the ground field into two elliptic curves. Direct point counting for $Y^2=H_2(X)$ gives 6 points over $\F_7$ and 42 over $\F_{49}$. Newton's identities give the Frobenius polynomial $X^4-2X^3-2X^2-14X+49$ over $\F_7$. If it factored into two elliptic Frobenius polynomials $(X^2-\alpha X+7)(X^2-\beta X+7)$ with integer traces, then $\alpha+\beta=2$, $\alpha\beta=-16$, impossible because $\alpha,\beta=1\pm\sqrt{17}$. This rules out a universal ground-field elliptic isogeny decomposition of this residual Jacobian.

\paragraph{Exact uniformity.}
For $q\equiv3,7\pmod8$, the reduced sign rules and endpoint checks using \eqref{eq:direct} give the upper bounds $d=4,3$, respectively. For an explicit positivity certificate use just the double-square conic and the joint two-row projector from \eqref{eq:threesigns}. Its empty coefficient $K$ and weighted genus $G$ are given in Table~\ref{tab:threebudget}. For reproducibility the coefficients of its 12 representatives are displayed there in the order $(\epsilon,j,k)$. They are obtained from \eqref{eq:coeff} with the five signs in \eqref{eq:threesigns}, combining the orbit and twist factors from \eqref{eq:threepolys}. The genus of a nonempty product is $\epsilon+j+k-1$. When $eh=-1$, the coefficient of $QPRST$ need not be estimated since $\Tr(H_4)=\Tr(H_5)=0$.
\begin{table}[htbp]\centering\small
\begin{tabular}{c|rr}\toprule
$q\bmod8$&3&7\\\midrule
$000$&6&4\\
$100$&0&4\\
$001$&16&$-8$\\
$101$&8&$-8$\\
$002$&4&0\\
$102$&8&0\\
$011$&8&0\\
$111$&0&0\\
$012$&0&$-8$\\
$112$&8&$-8$\\
$022$&$-2$&$-4$\\
$122$&0&$-4$\\\midrule
$d$&4&3\\
$K$&6&4\\
$G$&66&60\\
Former sufficient cutoff&747&1311\\\bottomrule
\end{tabular}
\caption{Highest-frequency projection coefficients and genus budgets for $u=\pm3$.}\label{tab:threebudget}
\end{table}
The improved integer bound in Lemma~\ref{lem:scaledtrace} applies to each product of $Q,P,R,S,T$, because its branch points are defined over $\F_{q^2}$. The conic parametrization is over $\F_q$ and, since $e=-1$, there are no rational points at geometric infinity on the affine conic. The omitted values $t=\pm4$ correspond to $r=0,\infty,\pm1$; the values $t=\pm2$ correspond to the roots of $P,R,S,T$ and occur only if $\eta(3)=1$.

Write $\Phi(\boldsymbol\tau)=\sum_{\boldsymbol\sigma}I_d(\boldsymbol\sigma)\prod_{i=1}^5(1+\sigma_i\tau_i)$, where $I_d$ is the sum of the two indicators of the highest count obtained from \eqref{eq:threesigns} and \eqref{eq:signrule}. For an omitted point evaluate the homogeneous quadratic forms, using their leading coefficients at $r=\infty$. With $k=\eta(3)$, the four axis sign vectors are
\[
 (1,1,-k,1,1),\ (1,-k,1,1,1),\ (h,-h,-h,hk,-h),\ (h,-h,-h,-h,hk).
\]
Inserting these in the 32-term projector gives total $128$ for $h=-1$, and zero for $h=1$. At a root of one of $P,R,S,T$, exactly one of the five signs is zero. Summing over its two possible completions in the same projector gives the maximum $32$ for $h=-1$, and $16$ for $h=1$ (for each of the four zero positions). Therefore the deleted contribution is bounded by
\[
 b_3=\begin{cases}128+256\ind{\eta(3)=1},&h=-1,\\128\ind{\eta(3)=1},&h=1.\end{cases}
\]
Each ordinary valid fiber contributes four times 32 times the two-row indicator, so
\begin{equation}\label{eq:threebound}
 \omega_d\ge(q-1)\max\left\{0,\left\lceil\frac{K(q+1)-G M_2(q)-b_3}{256}\right\rceil\right\}.
\end{equation}
Using $b_3\le384$ for $h=-1$ and $b_3\le128$ for $h=1$ gives the new sufficient cutoffs $595$ and $935$, respectively. These follow by the same integer interval check as Table~\ref{tab:integer}; above the continuous positive root, use $M_2(q)\le2\sqrt q$. The finite verification of the remaining fields is supplied in the special-parameter computation.
\begin{theorem}\label{thm:three}
For $p>3$, the uniformity for $u=\pm3$ is $4$ when $q\equiv3\pmod8$ and $3$ when $q\equiv7\pmod8$, except for the fields in Table~\ref{tab:threeex}. In particular this rule holds for all $q>43$.
\end{theorem}
\begin{table}[htbp]\centering
\begin{tabular}{clc}\toprule
$q\bmod8$&Exceptional field sizes $q$&Actual uniformity\\\midrule
3&11, 19, 43&3\\
7&7&2\\\bottomrule
\end{tabular}
\caption{All exceptional field sizes for $u=\pm3$ in characteristic greater than three.}\label{tab:threeex}
\end{table}
\section{Conclusion}
The exact character-sum projection and its rational polynomial models determine the differential spectrum for $q\equiv3\pmod4$. The four-solution budget is $97$. The five-solution budgets are $321$ and $313$, with uniform refined sufficient cutoffs $412427$ and $392139$ in the two $A$-layers. The exact joint Kummer representation includes a nonzero conductor contribution at infinity and does not lower these budgets. Elementary trace congruences and the two-adic endpoint refinement further sharpen the residue-class cutoffs without enlarging the finite searches. The computationally assisted classification is sharp at $827$ and $4219$, so these numbers cannot be decreased for all generic parameters in their respective layers. Special parameters have separate spectral formulas; for $u=\pm3$, the last exceptional field is $43$ in the current residue class. The rank certificate establishes uniqueness only for rational constant-coefficient combinations of the specified merged trace library within the fixed sign layers. It is not a lower bound on all possible character-sum estimates: new quotient curves, parameter-dependent identities, common partial Jacobian factors, or nonlinear joint trace bounds may still reduce the budgets. Reducing the remaining gap between the sufficient analytic bounds and the sharp thresholds without exhaustive computation remains an open problem.

\end{document}